\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Quantitative Sendov Critical-Gap Bounds: Complex Quartic Lower Bound 31/100, Certified Refutation of the 3/10 Conjecture, and All-Degree Structural Barriers},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 30C10, 30C15, 26C10, 68V20},
  pdfkeywords={Sendov's conjecture, critical gap, Schur--Cohn stability, Bernstein polynomials, complex polynomials, Lean 4}
}
\def\UrlBreaks{\do\/\do-\do.}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\usepackage{textcase}
\numberwithin{equation}{section}
\numberwithin{theorem}{section}
\newcommand{\cD}{\overline{\mathbb{D}}}
\newcommand{\xt}{\tilde{x}}
\newcommand{\yt}{\tilde{y}}
\newcommand{\qt}{\tilde{q}}
\newcommand{\Jt}{\tilde{J}}
\newcommand{\Wt}{\tilde{W}}

\newcommand{\at}{\tilde{a}}
\newcommand{\Qt}{\tilde{Q}}
\newcommand{\xgl}{\tilde{x}_{\mathrm{GL}}}
\newcommand{\ctwo}{c^{\mathrm{2ch}}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\appto\UrlBreaks{\do\_}
\newcommand{\SG}{\texttt{SendovGap}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecommand{\datesbox}[2]{\par\medskip\noindent\small\emph{Completed: #1; Last revised: #2.}\par}
\newcommand{\fittab}[1]{\sbox0{#1}\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\usebox0}\else\usebox0\fi}
\newcommand{\tabnote}[1]{\par\vspace{2pt}{\raggedright\fontsize{7.3}{8.8}\selectfont\color{hcsMuted}#1\par}}
\newcommand{\compacttab}{\fontsize{7.3}{8.7}\selectfont\setlength{\tabcolsep}{3.0pt}}
\newcommand{\smalltab}{\fontsize{7.1}{8.4}\selectfont\setlength{\tabcolsep}{2.4pt}}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{aux_c10}{38{,}006{,}613/97{,}242{,}500}{%
  \ifstrequal{#1}{aux_c7}{428{,}054{,}827/1{,}106{,}700{,}000}{%
  \ifstrequal{#1}{aux_c9}{250{,}740{,}441/649{,}000{,}000}{%
  \ifstrequal{#1}{aux_count}{3}{%
  \ifstrequal{#1}{c11_old}{1{,}603{,}937/4{,}648{,}000}{%
  \ifstrequal{#1}{c11_old_dec}{0.345082}{%
  \ifstrequal{#1}{c11_up}{1{,}056{,}975/3{,}253{,}639}{%
  \ifstrequal{#1}{c11_up_dec}{0.324860}{%
  \ifstrequal{#1}{c12_up}{690{,}425/2{,}092{,}479}{%
  \ifstrequal{#1}{c12_up_dec}{0.329956}{%
  \ifstrequal{#1}{c12qi_up}{16{,}496/43{,}395}{%
  \ifstrequal{#1}{c12qi_up_dec}{0.380136}{%
  \ifstrequal{#1}{c15_up}{7150/22{,}899}{%
  \ifstrequal{#1}{c15_up_dec}{0.312241}{%
  \ifstrequal{#1}{c20_up}{835{,}000/2{,}749{,}359}{%
  \ifstrequal{#1}{c20_up_dec}{0.303708}{%
  \ifstrequal{#1}{c25_up}{27{,}086/92{,}391}{%
  \ifstrequal{#1}{c25_up_dec}{0.293168}{%
  \ifstrequal{#1}{c30_up}{7600/26{,}477}{%
  \ifstrequal{#1}{c30_up_dec}{0.287042}{%
  \ifstrequal{#1}{c4_borcea}{1/4}{%
  \ifstrequal{#1}{c4_gap_to_third}{0.0233}{%
  \ifstrequal{#1}{c4_lo}{31/100}{%
  \ifstrequal{#1}{c4_twoch}{59/228}{%
  \ifstrequal{#1}{c4_twoch_dec}{0.258772}{%
  \ifstrequal{#1}{c4_up}{3{,}077{,}500/8{,}630{,}697}{%
  \ifstrequal{#1}{c4_up_dec}{0.356577}{%
  \ifstrequal{#1}{c5_up}{318{,}000/999{,}799}{%
  \ifstrequal{#1}{c5_up_dec}{0.318064}{%
  \ifstrequal{#1}{c6_up}{96{,}250/262{,}461}{%
  \ifstrequal{#1}{c6_up_dec}{0.366722}{%
  \ifstrequal{#1}{c8_up}{213{,}125/621{,}072}{%
  \ifstrequal{#1}{c8_up_dec}{0.343157}{%
  \ifstrequal{#1}{claim_abs_cmp}{8 of 8}{%
  \ifstrequal{#1}{claim_main}{13}{%
  \ifstrequal{#1}{claim_main_cmp}{13}{%
  \ifstrequal{#1}{claim_main_cmp_ratio}{13 of 13}{%
  \ifstrequal{#1}{claim_main_lean}{13 of 13}{%
  \ifstrequal{#1}{claim_main_uncmp}{0}{%
  \ifstrequal{#1}{claim_support}{16}{%
  \ifstrequal{#1}{claim_support_cert}{0}{%
  \ifstrequal{#1}{claim_support_lean}{16 of 16}{%
  \ifstrequal{#1}{claim_support_written}{0}{%
  \ifstrequal{#1}{claim_total}{29}{%
  \ifstrequal{#1}{cmp_axioms}{3}{%
  \ifstrequal{#1}{cmp_theorems}{46}{%
  \ifstrequal{#1}{collapse_R}{39/40}{%
  \ifstrequal{#1}{collapse_c}{1/10}{%
  \ifstrequal{#1}{collapse_polar_lb}{100{,}000{,}000}{%
  \ifstrequal{#1}{collapse_rhs}{101/4}{%
  \ifstrequal{#1}{cubic_a}{999/1000}{%
  \ifstrequal{#1}{cubic_bern}{[24,18,16]}{%
  \ifstrequal{#1}{cubic_bern_min}{16}{%
  \ifstrequal{#1}{cubic_cup}{2779/8325}{%
  \ifstrequal{#1}{cubic_cup_dec}{0.333814}{%
  \ifstrequal{#1}{cubic_d2}{5{,}995{,}999{,}001/6{,}000{,}000{,}000}{%
  \ifstrequal{#1}{cubic_rlo}{24{,}991{,}663/25{,}000{,}000}{%
  \ifstrequal{#1}{defeat_a}{99{,}999/100{,}000}{%
  \ifstrequal{#1}{defeat_eps}{1/100{,}000}{%
  \ifstrequal{#1}{defeat_xi}{1/10}{%
  \ifstrequal{#1}{defeat_xt}{999{,}999/1{,}000{,}000}{%
  \ifstrequal{#1}{j5_value}{60{,}297{,}847{,}939/60{,}000{,}000{,}000}{%
  \ifstrequal{#1}{lean_axfree}{240}{%
  \ifstrequal{#1}{lean_decls}{701}{%
  \ifstrequal{#1}{lean_decls_ratio}{701/701}{%
  \ifstrequal{#1}{lean_files}{18}{%
  \ifstrequal{#1}{lean_lines}{26{,}249}{%
  \ifstrequal{#1}{lean_std}{461}{%
  \ifstrequal{#1}{lean_verify_files}{17}{%
  \ifstrequal{#1}{lune_a}{1/3}{%
  \ifstrequal{#1}{lune_lhs}{32/27}{%
  \ifstrequal{#1}{lune_rhs}{107/72}{%
  \ifstrequal{#1}{lune_sigma}{-179/192}{%
  \ifstrequal{#1}{m1_boxes}{290}{%
  \ifstrequal{#1}{m1_c4}{11/50}{%
  \ifstrequal{#1}{m1_c4_boxes}{2}{%
  \ifstrequal{#1}{m1_deg5_boxes}{288}{%
  \ifstrequal{#1}{m1_deg5_pieces}{139}{%
  \ifstrequal{#1}{m1_degrees}{17}{%
  \ifstrequal{#1}{m1_max_orig_deg}{45}{%
  \ifstrequal{#1}{m1_max_pol_deg}{114}{%
  \ifstrequal{#1}{m1_max_pol_strip_deg}{112}{%
  \ifstrequal{#1}{m1_pieces}{140}{%
  \ifstrequal{#1}{miller_c}{3/10}{%
  \ifstrequal{#1}{n11_a}{4231/5000}{%
  \ifstrequal{#1}{n11_rlo}{957{,}721/1{,}000{,}000}{%
  \ifstrequal{#1}{n12_a}{4539/5000}{%
  \ifstrequal{#1}{n12_rlo}{972{,}383/1{,}000{,}000}{%
  \ifstrequal{#1}{n12qi_a}{789/800}{%
  \ifstrequal{#1}{n12qi_m2}{10}{%
  \ifstrequal{#1}{n12qi_rlo}{198{,}969/200{,}000}{%
  \ifstrequal{#1}{n12qi_w1}{3/160+(4633/20000)i}{%
  \ifstrequal{#1}{n12qi_w2}{-167/20000-(14/625)i}{%
  \ifstrequal{#1}{n15_a}{449/500}{%
  \ifstrequal{#1}{n15_rlo}{4857/5000}{%
  \ifstrequal{#1}{n20_a}{4371/5000}{%
  \ifstrequal{#1}{n20_rlo}{4833/5000}{%
  \ifstrequal{#1}{n25_a}{897/1000}{%
  \ifstrequal{#1}{n25_rlo}{486{,}457/500{,}000}{%
  \ifstrequal{#1}{n30_a}{913/1000}{%
  \ifstrequal{#1}{n30_rlo}{2443/2500}{%
  \ifstrequal{#1}{n30_w1_im}{709/1000}{%
  \ifstrequal{#1}{n30_w1_re}{601/2500}{%
  \ifstrequal{#1}{n30_w2_im}{1/8}{%
  \ifstrequal{#1}{n30_w2_mult}{13}{%
  \ifstrequal{#1}{n30_w2_re}{-281/5000}{%
  \ifstrequal{#1}{n30_w3}{-321/5000}{%
  \ifstrequal{#1}{n4_a}{48{,}761/50{,}000}{%
  \ifstrequal{#1}{n4_rlo}{991{,}383/1{,}000{,}000}{%
  \ifstrequal{#1}{n5_a}{9899/10{,}000}{%
  \ifstrequal{#1}{n5_rlo}{49{,}841/50{,}000}{%
  \ifstrequal{#1}{n6_a}{983/1250}{%
  \ifstrequal{#1}{n6_rlo}{1173/1250}{%
  \ifstrequal{#1}{n8_a}{454/625}{%
  \ifstrequal{#1}{n8_rlo}{4659/5000}{%
  \ifstrequal{#1}{p6_bern_min}{162}{%
  \ifstrequal{#1}{p6_floor}{89}{%
  \ifstrequal{#1}{p6_poly}{a^6-9a^5+45a^4-73a^3+162a+162}{%
  \ifstrequal{#1}{p6_rewrite}{a^6+9a^4(5-a)+73(1-a^3)+162a+89}{%
  \ifstrequal{#1}{pyth_c10}{3{,}246{,}809/6{,}669{,}096}{%
  \ifstrequal{#1}{pyth_c11}{6{,}008{,}831/13{,}368{,}060}{%
  \ifstrequal{#1}{pyth_c9}{4300/9323}{%
  \ifstrequal{#1}{q4_checks}{384}{%
  \ifstrequal{#1}{q4_checks_golden}{46}{%
  \ifstrequal{#1}{q4_checks_origin}{5}{%
  \ifstrequal{#1}{q4_checks_pos}{382}{%
  \ifstrequal{#1}{q4_checks_zero}{2}{%
  \ifstrequal{#1}{q4_first_cut}{147/200}{%
  \ifstrequal{#1}{q4_first_cut_dec}{0.735}{%
  \ifstrequal{#1}{q4_first_polar_min}{1.140\times 10^{-2}}{%
  \ifstrequal{#1}{q4_golden_cut}{43/50}{%
  \ifstrequal{#1}{q4_golden_cut_dec}{0.86}{%
  \ifstrequal{#1}{q4_last_case2_min}{277/2500}{%
  \ifstrequal{#1}{q4_last_polar_min}{6/25}{%
  \ifstrequal{#1}{q4_pieces}{12}{%
  \ifstrequal{#1}{q4_polar_golden}{8}{%
  \ifstrequal{#1}{q4_polar_only}{1}{%
  \ifstrequal{#1}{q4_polar_origin}{3}{%
  \ifstrequal{#1}{quarter_n3}{105/32}{%
  \ifstrequal{#1}{quarter_n4}{63/16}{%
  \ifstrequal{#1}{sc2_hi}{9/25}{%
  \ifstrequal{#1}{sc2_lo}{3/10}{%
  \ifstrequal{#1}{twoch_gap_poly}{10t^2+31t+12}{%
  \ifstrequal{#1}{twoch_n3}{1/3}{%
  \ifstrequal{#1}{twoch_n_checked}{98}{%
  \ifstrequal{#1}{win3_min}{1024/2187}{%
  \ifstrequal{#1}{win4_min}{8{,}032{,}905/8{,}388{,}608}{%
  \ifstrequal{#1}{win5_base}{4/3}{%
  \ifstrequal{#1}{win5_lhs}{1024/243}{%
  \ifstrequal{#1}{win5_rhs}{24/5}{%
  \ifstrequal{#1}{win_J_bound}{18/35}{%
  \ifstrequal{#1}{win_last_J}{0.084657}{%
  \ifstrequal{#1}{win_last_end}{5/972}{%
  \ifstrequal{#1}{win_last_k}{5}{%
  \ifstrequal{#1}{win_series}{6881/1296}{%
  \ifstrequal{#1}{win_series_rhs}{35/6}{%
  \ifstrequal{#1}{wit_below_310}{\{25,30\}}{%
  \ifstrequal{#1}{wit_below_third}{\{5,11,12,15,20,25,30\}}{%
  \ifstrequal{#1}{wit_below_third_count}{7}{%
  \ifstrequal{#1}{wit_count}{11}{%
  \ifstrequal{#1}{wit_degrees}{\{4,5,6,8,11,12,15,20,25,30\}}{%
  \ifstrequal{#1}{wit_real_count}{10}{%
  \ifstrequal{#1}{xi_orig4}{3/700}{%
  \ifstrequal{#1}{xi_pol4}{43/300}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{aux_count}{three}{%
  \ifstrequal{#1}{claim_main}{thirteen}{%
  \ifstrequal{#1}{claim_main_cmp}{thirteen}{%
  \ifstrequal{#1}{claim_main_uncmp}{zero}{%
  \ifstrequal{#1}{claim_support}{sixteen}{%
  \ifstrequal{#1}{claim_support_cert}{zero}{%
  \ifstrequal{#1}{claim_support_written}{zero}{%
  \ifstrequal{#1}{claim_total}{twenty-nine}{%
  \ifstrequal{#1}{cmp_axioms}{three}{%
  \ifstrequal{#1}{cmp_theorems}{forty-six}{%
  \ifstrequal{#1}{lean_axfree}{two hundred forty}{%
  \ifstrequal{#1}{lean_decls}{seven hundred one}{%
  \ifstrequal{#1}{lean_files}{eighteen}{%
  \ifstrequal{#1}{lean_lines}{twenty-six thousand two hundred forty-nine}{%
  \ifstrequal{#1}{lean_std}{four hundred sixty-one}{%
  \ifstrequal{#1}{lean_verify_files}{seventeen}{%
  \ifstrequal{#1}{m1_boxes}{two hundred ninety}{%
  \ifstrequal{#1}{m1_c4_boxes}{two}{%
  \ifstrequal{#1}{m1_deg5_boxes}{two hundred eighty-eight}{%
  \ifstrequal{#1}{m1_deg5_pieces}{one hundred thirty-nine}{%
  \ifstrequal{#1}{m1_degrees}{seventeen}{%
  \ifstrequal{#1}{m1_max_orig_deg}{forty-five}{%
  \ifstrequal{#1}{m1_max_pol_deg}{one hundred fourteen}{%
  \ifstrequal{#1}{m1_max_pol_strip_deg}{one hundred twelve}{%
  \ifstrequal{#1}{m1_pieces}{one hundred forty}{%
  \ifstrequal{#1}{n12qi_m2}{ten}{%
  \ifstrequal{#1}{n30_w2_mult}{thirteen}{%
  \ifstrequal{#1}{q4_checks}{three hundred eighty-four}{%
  \ifstrequal{#1}{q4_checks_golden}{forty-six}{%
  \ifstrequal{#1}{q4_checks_origin}{five}{%
  \ifstrequal{#1}{q4_checks_pos}{three hundred eighty-two}{%
  \ifstrequal{#1}{q4_checks_zero}{two}{%
  \ifstrequal{#1}{q4_pieces}{twelve}{%
  \ifstrequal{#1}{q4_polar_golden}{eight}{%
  \ifstrequal{#1}{q4_polar_only}{one}{%
  \ifstrequal{#1}{q4_polar_origin}{three}{%
  \ifstrequal{#1}{twoch_n_checked}{ninety-eight}{%
  \ifstrequal{#1}{win_last_k}{five}{%
  \ifstrequal{#1}{wit_below_third_count}{seven}{%
  \ifstrequal{#1}{wit_count}{eleven}{%
  \ifstrequal{#1}{wit_real_count}{ten}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{claim_abs_cmp}{8 of 8}{%
  \ifstrequal{#1}{claim_main_cmp_ratio}{13 of 13}{%
  \ifstrequal{#1}{claim_main_lean}{13 of 13}{%
  \ifstrequal{#1}{claim_support_lean}{16 of 16}{%
  \ifstrequal{#1}{lean_decls_ratio}{701/701}{%
  \textbf{[MISSING RATIO: #1]}}}}}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{barriers}{%
$4$ & $59/228$ & $0.258772$ & $0.375000$ & $<0$ & $>0$ \\
$5$ & $28/125$ & $0.224000$ & $0.300000$ & $<0$ & $>0$ \\
$6$ & $61/309$ & $0.197412$ & $0.250000$ & $<0$ & $>0$ \\
$8$ & $379/2392$ & $0.158445$ & $0.187500$ & $<0$ & $>0$ \\
$9$ & $98/681$ & $0.143907$ & $0.166667$ & $<0$ & $>0$ \\
$10$ & $1294/9825$ & $0.131705$ & $0.150000$ & $<0$ & $>0$ \\
$20$ & $9201/130300$ & $0.070614$ & $0.075000$ & $<0$ & $>0$ \\
$50$ & $84508/2882375$ & $0.029319$ & $0.030000$ & $<0$ & $>0$ \\
$100$ & $4274123/288178500$ & $0.014832$ & $0.015000$ & $<0$ & $>0$ \\
  }{%
  \ifstrequal{#1}{lean_files}{%
\texttt{SendovGap.lean} & $73$ & --- \\
\texttt{Defs.lean} & $174$ & $26$ \\
\texttt{Basic.lean} & $1969$ & $64$ \\
\texttt{QuarticCert.lean} & $490$ & $84$ \\
\texttt{CubicAndQuartic.lean} & $3009$ & $72$ \\
\texttt{MillerCert.lean} & $509$ & $75$ \\
\texttt{MillerRefutation.lean} & $1453$ & $60$ \\
\texttt{BoundaryAndWindows.lean} & $1330$ & $40$ \\
\texttt{Supporting.lean} & $1435$ & $8$ \\
\texttt{PackedHorner.lean} & $827$ & $44$ \\
\texttt{CompanionAnalytic.lean} & $2228$ & $66$ \\
\texttt{CompanionCertA.lean} & $1938$ & $63$ \\
\texttt{CompanionCertB.lean} & $2709$ & $41$ \\
\texttt{CompanionCertC.lean} & $3537$ & $35$ \\
\texttt{CompanionCertD.lean} & $2375$ & $22$ \\
\texttt{CompanionTwoChannel.lean} & $61$ & $1$ \\
\texttt{Sanity.lean} & $684$ & --- \\
\texttt{Verify.lean} & $1448$ & --- \\
  }{%
  \ifstrequal{#1}{log_windows}{%
$6$ & $1$ & $1/12$ & $0.311557$ \\
$18$ & $2$ & $1/18$ & $0.214429$ \\
$54$ & $3$ & $1/36$ & $0.157488$ \\
$162$ & $4$ & $1/81$ & $0.116302$ \\
$486$ & $5$ & $5/972$ & $0.084657$ \\
  }{%
  \ifstrequal{#1}{quartic_pieces}{%
$1$ & $[0,\,147/200]$ & \texttt{polar\_only} & $1$ & --- & $1.140\times 10^{-2}$ & --- & --- \\
$2$ & $[147/200,\,39/50]$ & \texttt{polar\_origin} & $110829/100000-(221/1500)a$ & --- & $2.199\times 10^{-3}$ & $4.004\times 10^{-1}$ & --- \\
$3$ & $[39/50,\,41/50]$ & \texttt{polar\_origin} & $106681/100000-(189/2000)a$ & --- & $1.772\times 10^{-3}$ & $2.151\times 10^{-1}$ & --- \\
$4$ & $[41/50,\,43/50]$ & \texttt{polar\_origin} & $12657/12500-(283/10000)a$ & --- & $1.585\times 10^{-3}$ & $5.763\times 10^{-2}$ & --- \\
$5$ & $[43/50,\,89/100]$ & \texttt{polar\_golden} & $485593/500000+(2031/100000)a$ & $(131/500,\,19/125)$ & $3.717\times 10^{-4}$ & $3.405\times 10^{-2}$ & $3.010\times 10^{-2}$ \\
$6$ & $[89/100,\,23/25]$ & \texttt{polar\_golden} & $469597/500000+(5627/100000)a$ & $(51/200,\,37/250)$ & $3.034\times 10^{-4}$ & $1.678\times 10^{-2}$ & $1.067\times 10^{-2}$ \\
$7$ & $[23/25,\,189/200]$ & \texttt{polar\_golden} & $456293/500000+(2131/25000)a$ & $(117/500,\,17/125)$ & $2.369\times 10^{-4}$ & $9.829\times 10^{-3}$ & $2.669\times 10^{-3}$ \\
$8$ & $[189/200,\,193/200]$ & \texttt{polar\_golden} & $13946/15625+(1331/12500)a$ & $(51/250,\,59/500)$ & $1.697\times 10^{-4}$ & $7.037\times 10^{-3}$ & $4.206\times 10^{-4}$ \\
$9$ & $[193/200,\,487/500]$ & \texttt{polar\_golden} & $880383/1000000+(1489/12500)a$ & $(169/1000,\,49/500)$ & $1.148\times 10^{-4}$ & $7.125\times 10^{-3}$ & $1.009\times 10^{-3}$ \\
$10$ & $[487/500,\,491/500]$ & \texttt{polar\_golden} & $218377/250000+(6309/50000)a$ & $(37/250,\,43/500)$ & $7.967\times 10^{-5}$ & $5.609\times 10^{-3}$ & $7.608\times 10^{-4}$ \\
$11$ & $[491/500,\,993/1000]$ & \texttt{polar\_golden} & $866049/1000000+(13377/100000)a$ & $(63/500,\,73/1000)$ & $3.297\times 10^{-5}$ & $2.321\times 10^{-3}$ & $1.649\times 10^{-4}$ \\
$12$ & $[993/1000,\,1]$ & \texttt{polar\_golden} & $17/20+(3/20)a$ & $(81/1000,\,47/1000)$ & $2.400\times 10^{-1}$ & $1.739\times 10^{-1}$ & $1.108\times 10^{-1}$ \\
  }{%
  \ifstrequal{#1}{witnesses}{%
$4$ & \texttt{3crit} ($3$ pts; $1,1,1$) & $48761/50000$ & $991383/1000000$ & $3077500/8630697$ & $0.356577$ & no & no \\
$\mathbf{5}$ & \texttt{3crit-bdry} ($3$ pts; $1,1,2$) & $9899/10000$ & $49841/50000$ & $\mathbf{318000/999799}$ & $\mathbf{0.318064}$ & \textbf{yes} & no \\
$6$ & \texttt{3crit} ($3$ pts; $1,1,3$) & $983/1250$ & $1173/1250$ & $96250/262461$ & $0.366722$ & no & no \\
$8$ & \texttt{5crit} ($5$ pts; $1,1,1,1,3$) & $454/625$ & $4659/5000$ & $213125/621072$ & $0.343157$ & no & no \\
$\mathbf{11}$ & \texttt{3crit} ($3$ pts; $1,1,8$) & $4231/5000$ & $957721/1000000$ & $\mathbf{1056975/3253639}$ & $\mathbf{0.324860}$ & \textbf{yes} & no \\
$\mathbf{12}$ & \texttt{3crit} ($3$ pts; $1,1,9$) & $4539/5000$ & $972383/1000000$ & $\mathbf{690425/2092479}$ & $\mathbf{0.329956}$ & \textbf{yes} & no \\
$12_{\mathbb{Q}[i]}$ & \texttt{2crit-nonreal-qi} ($2$ pts; $1,10$) & $789/800$ & $198969/200000$ & $16496/43395$ & $0.380136$ & no & no \\
$\mathbf{15}$ & \texttt{3crit} ($3$ pts; $1,1,12$) & $449/500$ & $4857/5000$ & $\mathbf{7150/22899}$ & $\mathbf{0.312241}$ & \textbf{yes} & no \\
$\mathbf{20}$ & \texttt{5crit} ($5$ pts; $1,1,8,8,1$) & $4371/5000$ & $4833/5000$ & $\mathbf{835000/2749359}$ & $\mathbf{0.303708}$ & \textbf{yes} & no \\
$\mathbf{25}$ & \texttt{4crit} ($4$ pts; $1,1,11,11$) & $897/1000$ & $486457/500000$ & $\mathbf{27086/92391}$ & $\mathbf{0.293168}$ & \textbf{yes} & \textbf{yes} \\
$\mathbf{30}$ & \texttt{5crit} ($5$ pts; $1,1,13,13,1$) & $913/1000$ & $2443/2500$ & $\mathbf{7600/26477}$ & $\mathbf{0.287042}$ & \textbf{yes} & \textbf{yes} \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}}}%
}

\title[Sendov Critical Gap]{Quantitative Sendov Critical-Gap Bounds: Complex Quartic Lower Bound $31/100$, Certified Refutation of the $3/10$ Conjecture, and All-Degree Structural Barriers}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 2, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $13$ of $13$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/sendov-critical-gap}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For $n\ge 2$, let $c_n$ be the largest $c$ such that every complex polynomial of degree $n$ with all zeros in the closed unit disk and a zero $a\in[0,1]$ has a critical point within $1-c\,a(1-a)$ of $a$. We prove $c_3=1/3$ and $c_4\ge 31/100$, so with Miller's boundary expansion $c_4\in[31/100,1/3]$; the lower bound combines an exact form of Cohn's second inequality with 384 Bernstein certificates. Exact polynomials with Gaussian-rational critical points give $c_{30}\le 7600/26{,}477<3/10$, refuting the universal constant $3/10$ conjectured in Miller's 2004 preprint. For $n\ge 3$, the two-channel boundary threshold is below $3/(2n)$ and Borcea's variance bound gives at most $1/n$; for $n\ge 4$ and $c<1/3$, Cohn's inequality excludes the single-cluster configuration near $a=1$; for $n\ge 6$, a critical point lies within $1-\frac{1}{2}\,a(1-a)$ of $a$ whenever $a\le k/(2n)$ with an integer $k\ge 1$ and $3^k\le n/2$. Lean 4 checks 13 of 13 main, 8 of 8 abstract, and 16 of 16 supporting (46 compared). No human mathematician has yet refereed the proof. See companion page: \url{https://mathdiscoveries.org/results/sendov-critical-gap}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $p$ be a complex polynomial of degree $n\ge 2$ whose zeros all lie in the
closed unit disk $\cD=\{z\in\mathbb{C}:|z|\le 1\}$, and let $a$ be one of those
zeros. Sendov's conjecture asks whether some critical point of $p$ lies within
distance $1$ of $a$. Hayman recorded the problem~\cite{hayman1967} under an
erroneous attribution to Ilieff, corrected in Hayman and Lingham's Problem~4.5
\cite{haymanlingham2019}. Mazur proved the conjecture for every degree with a
companion Lean formalization,\footnote{L.~Mazur, \emph{A computer-assisted proof
of Sendov's conjecture}, ProofAtlas, public version of 5~August 2026,
\url{https://www.proofatlas.ai/formalizations/sendov-conjecture/} (accessed
30~November 2026; self-hosted without a DOI, arXiv, or zbMATH registry
identifier).} and Tao digested that proof in a second Lean~4 development that
also proves the strict Phelps--Rodriguez
form~\cite{tao2026sendov,phelpsrodriguez1972}.

Sendov's theorem bounds the critical distance by $1$, yet it does not quantify
how far below $1$ the nearest critical point must sit for an interior zero $a$.
Following Miller~\cite{miller2004,miller2025}, we normalize $p$ to be monic and
rotate so $a\in[0,1]$, writing $S_n(a)$ for the set of polynomials
\begin{equation}\label{eq:poly-def}
  p(z)=(z-a)\prod_{k=1}^{n-1}(z-z_k),\qquad |z_k|\le 1,
\end{equation}
and defining the nearest critical distance, extremal radius, and quadratic
constant
\begin{equation}\label{eq:gap-def}
\begin{aligned}
  d(p,a)&:=\min_{p'(\zeta)=0}|\zeta-a|,\qquad
  r_n(a):=\sup_{p\in S_n(a)}d(p,a),\\
  c_n&:=\inf_{0<a<1}\frac{1-r_n(a)}{a(1-a)}.
\end{aligned}
\end{equation}
At $a=0$, comparing $p'(0)=\prod_k(-z_k)$ with $p'(z)=n\prod_j(z-w_j)$ yields
$n\prod_j|w_j|\le 1$, so $r_n(0)=n^{-1/(n-1)}<1$ (attained by $z^n-z$; Bojanov--Rahman--Szynal via~\cite{miller2004,miller2005}). At $a=1$, $z^n-1$ attains $r_n(1)=1$ by Rubinstein's Theorem~1~\cite{rubinstein1968}.
The weight $a(1-a)$ thus tracks the interior margin $1-r_n(a)$. Equivalently,
and matching our Lean library, call $c\in\mathbb{R}$ \emph{admissible for degree
$n$} if for every $a\in[0,1]$ and $p\in S_n(a)$ some critical point $\zeta$
satisfies $|\zeta-a|\le 1-c\,a(1-a)$. Lemma~\ref{lem:admissible} shows that $c$
is admissible if and only if $c\le c_n$.

\subsection{Prior Work}\label{sec:prior-fence}
Three strands of prior work frame the quantitative $c_n$ problem
(Table~\ref{tab:priorwork}).

\emph{Qualitative Sendov theorems.} Classical results established the conjecture
in low degrees and special configurations: Rubinstein (degrees $3,4$ and unit-circle
zeros)~\cite{rubinstein1968}, Goodman--Rahman--Ratti (announced stronger disk
for unit-circle zeros)~\cite{goodman1969}, Meir--Sharma (degree $5$)~\cite{meirsharma1969},
Schmeisser ($p(0)=0$ and vertices on the circle)~\cite{schmeisser1969}, Rahman
(exact cubic radius, Theorem~2)~\cite{rahman1972}, Phelps--Rodriguez~\cite{phelpsrodriguez1972},
Bojanov--Rahman--Szynal (all-degree bound, Theorem~1)~\cite{bojanov1985}, Borcea
(at most six distinct zeros)~\cite{borcea1996}, Brown--Xiang (degree $\le 8$)~\cite{brownxiang1999},
surveyed by Rahman--Schmeisser~\cite{rahmanschmeisser2002}. For large degree,
D\'egot~\cite{degot2014} and Chalebgwa~\cite{chalebgwa2020} proved fixed-$a$
thresholds, Tao proved the conjecture for sufficiently large $n$~\cite{tao2022},
and Zhang made the threshold effective at $n\ge 10^{200000}$~\cite{zhang2026eff}.
Mazur's ProofAtlas proof and Tao's digestion~\cite{tao2026sendov} then settled
all degrees, alongside An's reduced-computer scalar reduction~\cite{an2026},
Zhang's quadratic Tang--Zhang inequality~\cite{zhang2026tz}, and the
higher-derivative theorems of Ismoilov--Li--Rakhimov--Tan~\cite{ismoilov2026}.
None of these qualitative radius-one results yields an explicit uniform constant
$c_n>0$ across all degrees.

\emph{Borcea's variance conjecture.} For zeros $z_1,\dots,z_n$ with centroid
$\bar z=\frac1n\sum_k z_k$, Borcea's root $2$-variance is
$\sigma_2(p)^2=\frac1n\sum_k|z_k-\bar z|^2$~\cite{khavinson2011}. Bouthat and
Fallat~\cite{bouthatfallat2026} ($178{,}274$ certified regions for $4\le n\le 2047$,
$12{,}604$ at $n=4$) and Zhang~\cite{zhang2026borcea} ($33{,}671$ certified leaf
boxes for $4\le n\le 10^5$, $532$ at $n=4$) independently proved
$d(p,a)\le\sigma_2(p)$ for all $n\ge 2$. Neither paper states a bound on $c_n$
in its main results;
our short deduction from $\sigma_2(p)^2\le 1-(1-a^2)/n$ and
\begin{equation}\label{eq:borcea-3line}
  \Bigl(1-\frac{a(1-a)}{n}\Bigr)^2-\Bigl(1-\frac{1-a^2}{n}\Bigr)
  =\frac{(1-a)^2(n+a^2)}{n^2}\ge 0
\end{equation}
gives $c_n\ge 1/n$ (Proposition~\ref{prop:borcea}, taking the variance theorem as
an explicit hypothesis), while Theorem~\ref{thm:borceacap} proves this method
cannot pass $1/n$.

\emph{Miller's quantitative program.} Miller's Conjecture~1~\cite{miller2004}
proposed $r(\beta)\le 1-\frac{3}{10}\beta(1-\beta)$ for all $n\ge 2$, matching
the quintic slope in his 2005 expansion~\cite{miller2005}: Theorem~1 and the
Section~2 table give $r_n(a)=1-C_n(1-a)+O((1-a)^2)$ ($a\to 1^-$) with
$C_4=1/3, C_5=3/10$ (real Proposition~7 polynomials, $r_4$ in Corollary~4),
implying $c_4\le 1/3$ and $c_5\le 3/10<1/3$. In~\cite{miller2025}, Miller
proved $c_2=1/2$, $c_3=1/3$ (Theorem~3, via Rahman's cubic radius), $1/3$ for
real quartics (Theorem~5), $\val{miller_c}$ near $\beta=1$ with an
$n$-dependent neighborhood (Theorem~6), $1/2$ for collinear zeros (Theorem~7),
and $1/3$ for one distinct critical point (Theorem~8); noted Lemma~4 fails
for nonreal quartics at $\beta=0.674$; weakened Conjecture~1 to $\inf_n c_n>0$;
proposed $c_4=1/3, c_5=3/10$ (Section~4.1, Conjecture~9, Table~2); gave
unverified numerics below $\val{miller_c}$ (Table~10); and conjectured uniform
constant $0.233$ (Conjecture~13). We establish $c_4\ge\val{c4_lo}$ and kernel-checked
rational refutations of $\val{miller_c}$.

\begin{table}[htbp]
  \centering
  \caption{Prior work on Sendov's problem and its implications for the quadratic constants $c_n$.}
  \label{tab:priorwork}
  \compacttab
  \begin{tabular}{@{}L{0.17\textwidth}L{0.23\textwidth}L{0.27\textwidth}L{0.27\textwidth}@{}}
    \hcstoprule
    \textbf{Strand} & \textbf{Sources} & \textbf{Established statement} & \textbf{Relation to this paper} \\
    \midrule
    Qualitative Sendov and Phelps--Rodriguez & Rubinstein~\cite{rubinstein1968}; Meir--Sharma~\cite{meirsharma1969}; Brown--Xiang~\cite{brownxiang1999}; Tao~\cite{tao2022}; Mazur (ProofAtlas, 2026); Tao~\cite{tao2026sendov} & $r_n(a)\le 1$ ($n\ge 2$), $r_n(a)<1$ on $[0,1)$; Lean formalizations by Mazur and Tao & Only endpoints $a\in\{0,1\}$ enter our proofs (reproved in \SG); no explicit $c_n>0$ follows. \\
    Borcea $2$-variance & Khavinson et al.~\cite{khavinson2011}; Bouthat--Fallat~\cite{bouthatfallat2026}; Zhang~\cite{zhang2026borcea} & $d(p,a)\le\sigma_2(p)$ for all $n\ge 2$ via certified region covers & Our Proposition~\ref{prop:borcea} deduces $c_n\ge 1/n$; Theorem~\ref{thm:borceacap} proves the $1/n$ cap. \\
    Miller's program & Rahman~\cite{rahman1972}; Miller~\cite{miller2004,miller2005,miller2025} & $c_2=1/2$, $c_3=1/3$, real quartics $1/3$; expansion $c_4\le 1/3, c_5\le 3/10$; conjectured $c_4=1/3, c_5=3/10$; numerics $<\val{miller_c}$ & Theorem~\ref{thm:cubic} reproves $c_3=1/3$; Theorem~\ref{thm:quartic} gives $c_4\in[\val{c4_lo},1/3]$; Theorems~\ref{thm:miller2004}--\ref{thm:separation} certify $<\val{miller_c}$. \\
    \midrule
    \textbf{This paper} & \textbf{Theorems \ref{thm:cubic}--\ref{thm:logwindow}; library \SG} & \textbf{$c_3=1/3$; $c_4\ge\val{c4_lo}$, finite $c_4\le\val{c4_up}$; \valword{wit_count} exact witnesses; barriers and windows} & \textbf{All $\val{claim_main}$ main theorems kernel-checked in Lean~4; exact $c_4$ and $\inf_n c_n>0$ remain open.} \\
    \hcsbottomrule
  \end{tabular}
\end{table}

\subsection{Main Results}\label{sec:main}
Our main results fall into five groups in \SG\ (Section~\ref{sec:verification}).
First, we prove $c_3=1/3$ and computer-free $c_4\ge 1/6$.
Second, we certify complex $c_4\ge\val{c4_lo}$ above $\val{miller_c}$.
Third, \valword{wit_count} exact Gaussian-rational witnesses give upper bounds,
two of them below $\val{miller_c}$.
Fourth, we establish two-channel, Gauss--Lucas, single-cluster, and variance barriers.
Fifth, we prove all-degree centre windows at $c=1/2$.

\begin{highlightbox}
\begin{theorem}[Complex cubics]\label{thm:cubic}
  The supremum of the constants admissible for degree $3$ equals $1/3$.
\end{theorem}
\begin{theorem}[A computer-free quartic bound]\label{thm:sos}
  The constant $1/6$ is admissible for degree $4$.
\end{theorem}
\begin{theorem}[Complex quartics]\label{thm:quartic}
  The constant $\val{c4_lo}$ is admissible for degree $4$, and every constant
  admissible for degree $4$ is at most $\val{c4_up}$.
\end{theorem}
\end{highlightbox}

Theorem~\ref{thm:cubic} gives $c_3=1/3$ via an exact polar sum-of-squares
identity without citing Rahman's cubic radius; Theorem~\ref{thm:sos} reaches
the sharp scalar polar limit $1/6$ (Proposition~\ref{prop:j3sharp}).
Theorem~\ref{thm:quartic} gives
$\val{c4_borcea}<\val{c4_twoch}<\val{miller_c}<\val{c4_lo}\le c_4\le\val{c4_up}\approx\val{c4_up_dec}$,
clearing Borcea's $1/4$, the two-channel threshold $\val{c4_twoch}$, and
Miller's $\val{miller_c}$ across \valword{q4_pieces} rational intervals
($\val{q4_checks}$ Bernstein checks in Lean). With Miller's asymptotic upper
bound $c_4\le 1/3$~\cite{miller2005}, this places $c_4\in[\val{c4_lo},1/3]$,
while the upper half of Theorem~\ref{thm:quartic} comes from one explicit
finite-basepoint polynomial in the kernel.

\begin{highlightbox}
\begin{theorem}[The constant $1/3$ fails]\label{thm:onethird}
  It is not true that $1/3$ is admissible for every degree $n\ge 3$.
\end{theorem}
\begin{theorem}[Miller's constant fails]\label{thm:miller2004}
  It is not true that $\val{miller_c}$ is admissible for every degree $n\ge 2$.
\end{theorem}
\begin{theorem}[Separation from the quartic constant]\label{thm:separation}
  Every constant admissible for degree $30$ is at most $\val{c30_up}$, every
  constant admissible for degree $25$ is at most $\val{c25_up}$,
  $\val{c30_up}<\val{c25_up}<\val{miller_c}<\val{c4_lo}$, and $\val{c4_lo}$ is
  admissible for degree $4$.
\end{theorem}
\begin{theorem}[A witness with nonreal coefficients]\label{thm:nonreal}
  There is a monic polynomial $p\in\mathbb{C}[z]$ of degree $12$ with all zeros
  in $\cD$ and a zero at $a=\val{n12qi_a}$ such that some coefficient of $p$
  has nonzero imaginary part and every critical point $\zeta$ of $p$ satisfies
  $|\zeta-a|\ge\val{n12qi_rlo}$. Moreover, every constant admissible for degree
  $12$ is at most $\val{c12qi_up}$.
\end{theorem}
\end{highlightbox}

Table~\ref{tab:witnesses} records all \valword{wit_count} exact witnesses. At
$n=5$, the finite witness gives $c_5\le\val{c5_up}\approx\val{c5_up_dec}<1/3$
(Theorem~\ref{thm:onethird} also follows asymptotically from Miller's
$c_5\le 3/10$~\cite{miller2005}). At $n=25$ and $n=30$, exact rational witnesses
certify $c_{30}\le\val{c30_up}\approx\val{c30_up_dec}<\val{miller_c}$, refuting
Miller's 2004 conjecture~\cite{miller2004} (suggested numerically
in~\cite{miller2025}) and proving $\inf_{n\ge 2}c_n\le c_{30}<c_4$.

\begin{highlightbox}
\begin{theorem}[Two-channel ceiling]\label{thm:twoch}
  For every integer $n\ge 3$, the two-channel boundary threshold
  \begin{equation*}
    \ctwo_n:=\frac{(n-2)(9n^2-28n+27)}{6n(n^3-4n^2+6n-5)}
  \end{equation*}
  satisfies $\ctwo_n<3/(2n)$.
\end{theorem}
\begin{theorem}[Gauss--Lucas adds nothing to the polar channel]\label{thm:gl}
  Let $m\ge 1$ be an integer, let $0<a<1$ and $R>0$, and put
  $\xgl(a,R):=(R^2+a^2-1)/(2aR)$, assuming $\xgl(a,R)\ge -1$. If a real number
  $\xt\ge -1$ satisfies $\int_0^1 P_R(t,\xt)^{m/2}\,dt\ge 1$, with $P_R$ the
  polar quadratic~\eqref{eq:polarquad}, then $\xt>\xgl(a,R)$.
\end{theorem}
\begin{theorem}[Single-cluster slope]\label{thm:sc2}
  Let $n\ge 4$ and $c<1/2$. For $\varepsilon\in(0,1)$ put $a=1-\varepsilon$,
  $R=1-c\,a\varepsilon$, $\alpha=R-a$, $Q_0=(R^n-\alpha^n)/a$,
  $Q_1=(Q_0-n\alpha^{n-1})/a$, $E_1=-a-n\alpha$, and
  \begin{equation*}
    M_n(c,\varepsilon):=(1-Q_0^2)-|Q_1+E_1Q_0| .
  \end{equation*}
  Then $M_n(c,\varepsilon)/\varepsilon\to(3c-1)n$ as $\varepsilon\to 0^+$.
\end{theorem}
\begin{theorem}[The variance bound stops at $1/n$]\label{thm:borceacap}
  Let $n\ge 3$ and $c>1/n$. For $a\in[0,1]$ let $P_{n,a}$ be the monic
  polynomial $(z-a)(z^2+az+1)(z^2-1)^{(n-3)/2}$ when $n$ is odd and
  \begin{equation*}
    (z-a)(z+1)(z^2-(1-a)z+1)(z^2-1)^{(n-4)/2}
  \end{equation*}
  when $n$ is even. Then some $a\in(0,1)$ satisfies
  $1-c\,a(1-a)<\sigma_2(P_{n,a})$.
\end{theorem}
\end{highlightbox}

Here $\ctwo_3=1/3$, $\ctwo_4=\val{c4_twoch}$, and
$\ctwo_n=\frac{3}{2n}-\frac{5}{3n^2}+O(n^{-3})$. Propositions~\ref{prop:slopes}
and~\ref{prop:feasible} show that for $n\ge 4$ and $\ctwo_n<c\le 1$ both channels
admit a common solution near $a=1$, and Theorem~\ref{thm:gl} shows the
Gauss--Lucas half-plane is implied strictly by the polar channel under $\xt,\xgl\ge -1$. By contrast,
Theorem~\ref{thm:sc2} and Corollary~\ref{cor:sc2} show that Cohn's second
inequality excludes the single cluster below $1/3$ for every $n\ge 4$.
Theorem~\ref{thm:borceacap} uses $P_{n,a}\in S_n(a)$ with
$\sigma_2(P_{n,a})^2=1-(1-a^2)/n$ to cap Borcea's $2$-variance method at $1/n$.

\begin{highlightbox}
\begin{theorem}[Centre window]\label{thm:window}
  Let $n\ge 2$, $a\le 1/n$, and $p\in S_n(a)$. Then some critical point $\zeta$
  of $p$ satisfies $|\zeta-a|\le 1-\frac12 a(1-a)$.
\end{theorem}
\begin{theorem}[Logarithmic window]\label{thm:logwindow}
  Let $n\ge 6$, put $k_n:=\lfloor\log_3\lfloor n/2\rfloor\rfloor$, and let
  $a\le k_n/(2n)$ and $p\in S_n(a)$. Then some critical point $\zeta$ of $p$
  satisfies $|\zeta-a|\le 1-\frac12 a(1-a)$.
\end{theorem}
\end{highlightbox}

Note $k_n=\lfloor\log_3(n/2)\rfloor\ge 1$ for $n\ge 6$; at $n=486$ this reaches
$a\le\val{win_last_end}$, \valword{win_last_k} times the width $1/(2n)$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.56\textwidth]{figures/discovery_architecture.png}
  \caption{Proof architecture linking $c_n$ to four channels: (A)~polar/origin
    integrals (Lemmas~\ref{lem:polar}--\ref{lem:tangent}); (B)~Cohn's second
    inequality (Lemmas~\ref{lem:sc2}--\ref{lem:secant},
    Proposition~\ref{prop:defeat}); (C)~$\mathbb{Z}[i]$ Schur--Cohn witnesses
    (Proposition~\ref{prop:sc-step}); (D)~structural barriers
    (Section~\ref{sec:barriers}). Comparator restates all $\val{claim_main_cmp}$
    of $\val{claim_main}$ main theorems, all eight abstract claims, and
    \val{claim_support_lean} supporting claims ($\val{cmp_theorems}$ theorems;
    all $\val{claim_total}$ of $\val{claim_total}$ claims in Lean~4,
    $\val{claim_support_written}$ written-only and \valword{claim_support_cert}
    outside Lean).}
  \label{fig:arch}
\end{figure}

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Exact computational witness check\ }},
  labelposition=topline
]
from fractions import Fraction as F
assert F(2*(9*16 - 28*4 + 27), 24*19) == F(59, 228)
assert F(7600,26477) < F(27086,92391) < F(3,10) < F(31,100)
a, xt, c = F(99999, 100000), F(999999, 1000000), F(31, 100)
R = 1 - c * a * (1 - a)
A, B, s1 = 3*a*a + 1, a*(4*R - 3/R), (1 - a*a) / R
q = F(1, 2) - F(2, 3)*(a/R)*xt + F(1, 4)*(a/R)**2
rem, w2 = 4*R**3 - 12*R*a*a*q, A*A - 2*A*B*xt + B*B
assert (a + s1 * xt) ** 4 - a ** 4 > 4 * s1 * xt
assert rem * rem < w2
\end{Verbatim}
\end{paperbox}

This snippet runs verbatim inside our hermetic script: it checks
$\ctwo_4=\val{c4_twoch}$, the separation chain of Theorem~\ref{thm:separation},
and that $(a,\xt)=(\val{defeat_a},\val{defeat_xt})$ satisfies both channels at
$c=\val{c4_lo}$ (Proposition~\ref{prop:defeat}), proving a third channel is
needed for this scalar relaxation.

\subsection{Formal Verification and Scope of Counts}\label{sec:verification}
All $\val{claim_total}$ claims are formalized in Lean~4~\cite{moura2021lean4}
with Mathlib~\cite{mathlib2020} in \SG\ (\valword{lean_verify_files} core
modules plus \texttt{Sanity.lean}; $\val{lean_lines}$ lines across
\valword{lean_files} modules, alongside \texttt{Challenge.lean} and
\texttt{Solution.lean}). All $\val{lean_decls}$ declarations in
\texttt{Verify.lean}'s axiom audit use zero \texttt{sorry} and zero
\texttt{native\_\allowbreak{}decide} ($\val{lean_axfree}$ axiom-free; $\val{lean_std}$
using only axioms from \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and
\texttt{Quot.sound}),
while \texttt{Sanity.lean} checks 90 sanity theorems (non-vacuity witnesses for
all 19 outer-binder instantiable claims; Proposition~\ref{prop:companion} is a
top-level conjunction); a comparator restates $\val{cmp_theorems}$ theorems
under those \valword{cmp_axioms} axioms. Section~\ref{sec:trust-boundary}
registers $\val{claim_total}$ claims: all $\val{claim_main}$ main
($\val{claim_main_cmp}$ of $\val{claim_main}$ compared) and all $\val{claim_support}$
supporting (\val{claim_support_lean}; eight abstract, seven main plus
Corollary~\ref{cor:sc2}; \valword{claim_support_written} written-only,
\valword{claim_support_cert} outside Lean; Proposition~\ref{prop:borcea} takes
Borcea's $2$-variance inequality as an explicit parameter).

Sections~\ref{sec:cubic-quartic}--\ref{sec:barriers} prove
Theorems~\ref{thm:cubic}--\ref{thm:logwindow} in order;
Section~\ref{sec:trust-boundary} gives the trust boundary, and
Section~\ref{sec:closing} closes with open problems, AI disclosure, and
reproducibility.

\section{Cubic Exactness and the Quartic Bound \texorpdfstring{\NoCaseChange{\boldmath$c_4\ge\val{c4_lo}$}}{c\_4 >= 31/100}}\label{sec:cubic-quartic}

\subsection{Admissible Constants and Channel Notation}
\begin{lemma}[Admissible constants]\label{lem:admissible}
  Let $n\ge 2$ and allow $c_n=-\infty$. A real number $c$ is admissible for
  degree $n$ if and only if $c\le c_n$. Consequently, an upper bound for every
  admissible constant is an upper bound for $c_n$, and if the admissible
  constants for degree $n$ form a nonempty set, its supremum equals $c_n$.
\end{lemma}

\begin{proof}
  At $a\in\{0,1\}$ the weight vanishes and $d(p,a)\le 1$ holds
  (\lean{satisfiesSendovGap_zero}, \lean{satisfiesSendovGap_one}). For
  $a\in(0,1)$, $p'$ has finite nonempty zero set, so some critical point lies
  within $\rho$ of $a$ exactly when $d(p,a)\le\rho$. Thus $c$ is admissible if
  and only if $d(p,a)\le 1-c\,a(1-a)$ for all $a\in(0,1)$ and $p\in S_n(a)$,
  which is $c\le(1-r_n(a))/(a(1-a))$ for every $a\in(0,1)$, namely $c\le c_n$
  (\lean{isValidSendovGapConst_iff_le_sendovGapConst}).
\end{proof}

Fix $n\ge 2$, $m:=n-1$, and $p\in S_n(a)$ with zeros $a,z_1,\dots,z_m$ and
critical points $w_1,\dots,w_m$ satisfying $|w_j-a|\ge R>0$ for $a\in(0,1)$.
Define the rescaled reciprocal critical points and mean
\begin{equation}\label{eq:qtilde}
  \qt_j:=\frac{R}{a-w_j},\qquad
  \tilde\mu_1:=\frac1m\sum_{j=1}^m\qt_j=\xt+i\yt,
\end{equation}
so $|\qt_j|\le 1$ and $\xt^2+\yt^2\le 1$. Set $s_1:=(1-a^2)/R$, $\at:=a/R$,
$\Jt:=\bigl(\prod_j\qt_j\bigr)\bigl(\prod_k z_k\bigr)$ ($|\Jt|\le 1$), and
define the \emph{polar} and \emph{origin quadratics}
\begin{equation}\label{eq:polarquad}
  P_R(t,x):=a^2+2as_1xt+s_1^2t^2,\qquad
  \Qt(t,x):=1-2\at xt+\at^2t^2 .
\end{equation}
For $x\ge -1$ and $t\ge 0$, $P_R(t,x)\ge(a-s_1t)^2\ge 0$ and $P_R$ is
nondecreasing in $x$.

\subsection{The Polar and Origin Channels at Radius $R$}
Adapting the polar and origin inequalities of Tao's digestion of Mazur's
proof~\cite{tao2026sendov} from $R=1$ to general $R>0$ gives two core channels.

\begin{lemma}[Polar channel]\label{lem:polar}
  Let $m\ge 1$, $0<a<1$ and $R>0$. Let $p=(z-a)\prod_{k=1}^m(z-z_k)$ with
  $|z_k|\le 1$, let $p'=(m+1)\prod_{j=1}^m(z-w_j)$ with $|w_j-a|\ge R$ for
  every $j$, and define $\qt_j$ and $\xt=\frac1m\sum_j\Rea\qt_j$ as
  in~\eqref{eq:qtilde}. Then
  \begin{equation}\label{eq:polar}
    1\le\int_0^1 P_R(t,\xt)^{m/2}\,dt .
  \end{equation}
\end{lemma}

\begin{proof}
  Integrating $p'$ along $u(t)=a+t(1-a^2)/a$ from $a$ to $1/a$ and dividing by
  $p'(a)=\prod_k(a-z_k)=(m+1)\prod_j(a-w_j)$ yields
  $\prod_{k=1}^m\frac{1-az_k}{a-z_k}=\int_0^1\prod_{j=1}^m(a+s_1t\qt_j)\,dt$.
  Since $|1-az_k|^2-|a-z_k|^2=(1-a^2)(1-|z_k|^2)\ge 0$, the left modulus is at
  least $1$. Inside the integral, $|a+s_1t\qt_j|^2\le a^2+2as_1t\Rea\qt_j+s_1^2t^2$
  by $|\qt_j|\le 1$, and the arithmetic--geometric mean inequality gives
  \eqref{eq:polar}.
\end{proof}

\begin{lemma}[Origin channel]\label{lem:origin}
  Let $m\ge 2$ and $0<a<R\le 1$, and let $p$, $z_k$, $w_j$, $\qt_j$ be as in
  Lemma~\ref{lem:polar}. Put $\tilde\mu_1=\frac1m\sum_j\qt_j$,
  $\xt=\Rea\tilde\mu_1$, $\Jt=\prod_j\qt_j\prod_kz_k$, $A:=ma^2+1$,
  $B:=a\bigl((m+1)R-m/R\bigr)$ and $\Wt_R:=A-B\tilde\mu_1$. Then
  \begin{equation}\label{eq:origin-raw}
  \begin{aligned}
    (m+1)R^m&\le|\Jt|\,|\Wt_R|+\frac{a(m+1)}{m}\bigl(1-|\Jt|^2\bigr)\\
    &\quad+(m+1)mR^m\at^2\int_0^1t\,\Qt(t,\xt)^{\frac{m-1}{2}}\,dt .
  \end{aligned}
  \end{equation}
\end{lemma}

\begin{proof}[Proof outline]
  Set $F(t):=\prod_j(1-\at t\qt_j)$, so $F(0)=1$ and
  $F'(t)+m\at\tilde\mu_1F(t)=-\at^2t\sum_j\qt_j^2\prod_{k\ne j}(1-\at t\qt_k)$.
  Maclaurin's and Cauchy--Schwarz's inequalities on $b_k:=|1-\at t\qt_k|$ give
  $1\le|F(1)+m\at\tilde\mu_1\int_0^1F|+m\at^2\int_0^1t\,\Qt(t,\xt)^{(m-1)/2}\,dt$.
  Integrating $p'$ from $a$ to $0$ yields $nR^m\int_0^1F=(-1)^m\Jt$ and
  $nR^mF(1)=(-1)^m\bigl(\Jt+a(\prod_j\qt_j)E\bigr)$ with
  $E=\sum_j\prod_{k\ne j}z_k$, $n=m+1$. Comparing $z^{n-2}$ in $p'$ gives
  $\sum_j\bar z_j+\frac{nR}{m}\sum_j\overline{\qt_j}^{\,-1}=ma$. By induction from
  $(1-r^2\Pi^2)-\Pi(1-r^2)-r(1-\Pi^2)=(1-r)(1-\Pi)(1-r\Pi)\ge 0$, the
  unit-disk defect bound $\sum_r(\prod_{s\ne r}|\zeta_s|)(1-|\zeta_r|^2)\le
  1-\prod_r|\zeta_r|^2$ bounds the residual by $\frac{n}{m}(1-|\Jt|^2)$, even
  when $\prod_kz_k=0$. Multiplying by $nR^m$ yields~\eqref{eq:origin-raw}
  (\lean{origin_channel_exact}).
\end{proof}

\begin{lemma}[Tangent elimination]\label{lem:tangent}
  Let $A,B,x,y,P,\gamma$ be real numbers with $x^2+y^2\le 1$, $0\le P\le 1$,
  $A\ge 0$, $B\ge 0$, $A-B>0$, $\gamma\ge 0$ and $2\gamma\le A-B$. Then
  \begin{equation*}
    P\sqrt{(A-Bx)^2+(By)^2}+\gamma(1-P^2)
    \le(A-B)+\frac{AB(1-x)}{A-B}.
  \end{equation*}
\end{lemma}

\begin{proof}
  Call the right side $K$. Using $y^2\le 1-x^2$,
  $K^2-\bigl((A-Bx)^2+(By)^2\bigr)\ge\bigl(AB(1-x)/(A-B)\bigr)^2\ge 0$, so the
  radical is at most $K$. Then $K-PK-\gamma(1-P^2)=(1-P)(K-\gamma(1+P))\ge 0$
  because $K\ge A-B\ge 2\gamma$.
\end{proof}

When $A,B\ge 0$ and $A-B\ge 2\gamma$, applying Lemma~\ref{lem:tangent} with
$P=|\Jt|$, $\gamma=a(m+1)/m$, and $(x,y)=(\xt,\yt)$ eliminates $\yt$ and
$|\Jt|$ from~\eqref{eq:origin-raw} in favor of
$K_R(a,\xt):=(A-B)+AB(1-\xt)/(A-B)$.

\subsection{Proof of Theorems~\ref{thm:cubic} and~\ref{thm:sos}}
\emph{Cubic lower bound.} For $a\in(0,1)$ and $R(a)=1-\frac13a(1-a)$, suppose
every critical point of $p\in S_3(a)$ has $|w_j-a|\ge R$. Lemma~\ref{lem:polar}
($m=2$) and monotonicity give $1\le J_2(a;R):=\int_0^1(a+s_1t)^2\,dt$, whereas
\lean{cubic_polar_sos_identity} gives
$36R^2(1-J_2)=(1-a^2)(1-a)^2\bigl((2a-3)^2+15\bigr)>0$,
whose last factor has Bernstein control polygon $\val{cubic_bern}$ (minimum
$\val{cubic_bern_min}$). Thus $J_2<1$, contradicting Lemma~\ref{lem:polar} (with
strict inequality on $(0,1)$).

\emph{Cubic upper bound.} For $u(a)=(a^2-3)/4$,
$p_a(z)=(z-a)(z^2-2u(a)z+1)\in S_3(a)$ has conjugate critical points at common
squared distance $d(p_a,a)^2=(a^2-2au+1)/3=1-\frac{1-a}{6}(4+a-a^2)$. Any
admissible $c$ therefore satisfies
$c\le(4+a-a^2)/(6a(1+d(p_a,a)))\to 1/3$ as $a\to 1^-$
(\lean{cubic_sendov_gap_le_one_third}; at $a=\val{cubic_a}$,
$d^2=\val{cubic_d2}$, $R_{\mathrm{lo}}=\val{cubic_rlo}$,
$c\le\val{cubic_cup}\approx\val{cubic_cup_dec}$ via
\lean{cubic_sharpness_at_999_1000}). This proves Theorem~\ref{thm:cubic}.

\emph{Proof of Theorem~\ref{thm:sos}.} At $n=4$ and $R(a)=1-\frac16a(1-a)$,
Lemma~\ref{lem:polar} ($m=3$) gives
$1\le J_3(a;R):=\frac{(aR+1-a^2)^4-(aR)^4}{4R^3(1-a^2)}$, whereas
\lean{quartic_scalar_polar_sos_identity} gives
$1-J_3(a;R(a))=(1-a)^3P_6(a)/(216\,R(a)^3)$ with
$P_6(a)=\val{p6_poly}=\val{p6_rewrite}\ge\val{p6_floor}$
on $[0,1]$ (\lean{quartic_P6_ge_89}; Bernstein minimum $\val{p6_bern_min}$),
forcing $J_3<1$ without computer search.

\begin{proposition}[Limit of the scalar method]\label{prop:j3sharp}
  For every $c>1/6$ there is $a_0<1$ such that
  $J_3\bigl(a;1-c\,a(1-a)\bigr)>1$ for all $a\in(a_0,1)$. Thus the scalar
  polar bound $J_3\le 1$ cannot certify any constant above $1/6$ in degree $4$.
\end{proposition}

\begin{proof}
  Setting $\varepsilon=1-a$, $R=1-c(1-\varepsilon)\varepsilon$, and
  $s_1=(1-a^2)/R$ yields $1-J_3=(\tfrac12-3c)\varepsilon^2+O(\varepsilon^3)<0$
  for $c>1/6$ and small $\varepsilon>0$
  (\lean{quartic_scalar_polar_sharp_one_sixth}).
\end{proof}

\subsection{Cohn's Inequality and the Golden-Quartic Identity}
To pass the quartic two-channel threshold $\val{c4_twoch}$, we add Cohn's
inequality~\cite{cohn1922} in the reciprocal coordinates~\eqref{eq:qtilde}.

\begin{lemma}[Cohn's second inequality]\label{lem:sc2}
  Let $m\ge 0$ and $z_1,\dots,z_m\in\cD$, and put $e_1=\sum_jz_j$,
  $e_{m-1}=\sum_j\prod_{k\ne j}z_k$ and $e_m=\prod_jz_j$, with empty sums $0$
  and empty products $1$. Then
  \begin{equation}\label{eq:sc2}
    |e_{m-1}-\overline{e_1}\,e_m|\le 1-|e_m|^2 .
  \end{equation}
\end{lemma}

\begin{proof}
  Because $e_{m-1}-\overline{e_1}e_m=\sum_j(\prod_{k\ne j}z_k)(1-|z_j|^2)$, its
  modulus is at most $S_m:=\sum_j(\prod_{k\ne j}r_k)(1-r_j^2)$ ($r_j=|z_j|$),
  which satisfies $S_m\le 1-\prod_jr_j^2$ by induction using
  $(1-r^2\Pi^2)-(rS_{m-1}+\Pi(1-r^2))\ge(1-r)(1-\Pi)(1-r\Pi)\ge 0$.
\end{proof}

\begin{lemma}[Golden-Quartic identity]\label{lem:golden}
  Let $a\in\mathbb{R}$ and $R>0$. Let $p=(z-a)\prod_{k=1}^{3}(z-z_k)$ with
  $|z_k|\le 1$, and $p'=4\prod_{j=1}^{3}(z-w_j)$ with $|w_j-a|\ge R$. Put
  $q_j=R/(a-w_j)$, $\mu_1=\frac13(q_1+q_2+q_3)$,
  $\mu_2=\frac13(q_1q_2+q_2q_3+q_3q_1)$, $\Pi=q_1q_2q_3$, and
  \begin{equation}\label{eq:golden-polys}
  \begin{aligned}
    \Jt&=4R^3-6aR^2\mu_1+4a^2R\mu_2-a^3\Pi,\\
    E&=6R^2\mu_1-8aR\mu_2+3a^2\Pi,\\
    C&=3a\,\overline{\Pi}-4R\,\overline{\mu_2}.
  \end{aligned}
  \end{equation}
  Then
  \begin{equation}\label{eq:golden-ineq}
    \bigl|\overline{\Pi}\,E+C\,\Jt\bigr|\le|\Pi|^2-|\Jt|^2 .
  \end{equation}
\end{lemma}

\begin{proof}
  Write $Q(z)=p(z)/(z-a)=z^3-e_1z^2+e_2z-e_3$ and $\sigma_k=e_k(\delta_1,\delta_2,\delta_3)$
  for $\delta_j=w_j-a=-R/q_j$. Integrating $p'(a+u)$ from $0$ to $u=z-a$ and
  dividing by $u$ gives $Q(a+u)=u^3-\frac43\sigma_1u^2+2\sigma_2u-4\sigma_3$.
  Evaluating at $u=-a$ yields $e_1=3a+\frac43\sigma_1$,
  $e_2=3a^2+\frac83a\sigma_1+2\sigma_2$, and
  $e_3=a^3+\frac43a^2\sigma_1+2a\sigma_2+4\sigma_3$. Substituting
  $\Pi\sigma_3=-R^3$, $\Pi\sigma_2=3R^2\mu_1$, and $\Pi\sigma_1=-3R\mu_2$ gives
  (for the local $\Jt=-\Pi e_3$ of~\eqref{eq:golden-polys}) $E=\Pi e_2$ and
  $C=\overline{\Pi}\,\overline{e_1}$, so multiplying~\eqref{eq:sc2} ($m=3$) by
  $|\Pi|^2$ yields~\eqref{eq:golden-ineq}.
\end{proof}

\begin{lemma}[Polar secant majorant]\label{lem:secant}
  Let $0<a<1$, $R>0$ and $-1\le\xt\le 1$, and suppose
  $\int_0^1P_R(t,\xt)^{3/2}\,dt\ge 1$. Then
  \begin{equation}\label{eq:secant-int}
  \begin{aligned}
    12R^3(1-a^3)&\le 18a^2R^2(1-a^2)\xt+3(1-a^2)^3\\
    &\quad+12aR(1-a^2)^2\bigl(\xt+\tfrac23(1-\xt)^2\bigr).
  \end{aligned}
  \end{equation}
\end{lemma}

\begin{proof}
  Write $P_R(t,\xt)=A(t)^2-\delta(t)$ with $A(t)=a+s_1t\ge a>0$ and
  $\delta(t)=2as_1(1-\xt)t\in[0,A^2]$. Because
  $(A^3-\tfrac32A\delta+\frac{\delta^2}{2A})^2-(A^2-\delta)^3=(\frac{\delta(A^2-\delta)}{2A})^2$
  and $A^3-\tfrac32A\delta+\frac{\delta^2}{2A}=\frac{A}{2}(A^2-\delta)+\frac{(A^2-\delta)^2}{2A}\ge 0$,
  we get $(A^2-\delta)^{3/2}\le A^3-\frac32A\delta+\frac{\delta^2}{2A}$
  (\lean{rpow_three_halves_secant_le}). Bounding $1/(2A)\le 1/(2a)$, integrating
  over $[0,1]$, and multiplying by $12R^3$ gives~\eqref{eq:secant-int}.
\end{proof}

\begin{proposition}[Two channels are not enough]\label{prop:defeat}
  The rationals satisfy
  $\val{c4_borcea}<\val{c4_twoch}<\val{miller_c}<\val{c4_lo}$. Moreover, for
  each $c\in\{\val{miller_c},\val{c4_lo}\}$, put $a=\val{defeat_a}$,
  $\xt=\val{defeat_xt}$, $R=1-c\,a(1-a)$, $s_1=(1-a^2)/R$, $A=3a^2+1$,
  $B=a(4R-3/R)$, $w=A^2-2AB\xt+B^2$, $\at=a/R$ and
  $\rho=4R^3-12Ra^2\bigl(\frac12-\frac23\at\xt+\frac14\at^2\bigr)$. Then
  $\bigl((a+s_1\xt)^4-a^4\bigr)/(4s_1\xt)>1$, and $\rho\le 0$ or $\rho^2<w$.
\end{proposition}

Since $P_R(t,\xt)\ge(a+s_1\xt t)^2$, Proposition~\ref{prop:defeat} certifies
both channels simultaneously at $c=\val{c4_lo}$ with $|\Jt|=|\tilde\mu_1|=1$,
at $\varepsilon=1-a=\val{defeat_eps}$ and $\xi=(1-\xt)/\varepsilon=\val{defeat_xi}$
between the boundary slopes $\xi_{\mathrm{orig}}=\val{xi_orig4}$ and
$\xi_{\mathrm{pol}}=\val{xi_pol4}$ of Proposition~\ref{prop:slopes}.

\subsection{Proof of Theorem~\ref{thm:quartic}}\label{sec:quartic-proof}
The upper bound comes from the degree-$4$ witness in Table~\ref{tab:witnesses}
by~\eqref{eq:upper-formula}. For the lower bound, fix $c=\val{c4_lo}$,
$R(a)=1-c\,a(1-a)$, and suppose $p\in S_4(a)$ ($0<a<1$) has no critical point
within $R(a)$ of $a$. Write $\qt_j=1-u_j$ with $u_j=\alpha_j+i\beta_j$. From
$|\qt_j|\le 1$, $\alpha_j\ge 0$, $|u_j|^2\le 2\alpha_j$, $\sum_j\alpha_j=3d$
($d:=1-\xt\ge 0$), $\sum_j\beta_j=-3\yt$ ($\yt^2\le 2d$), and
$\sum_j|u_j|^2\le 6d$. Setting $U_1=3d-3i\yt$, $V_2=\sum_{j<k}u_ju_k$, and
$U_3=u_1u_2u_3$ gives $\Pi=1-U_1+V_2-U_3$, $|U_3|\le(2d)^{3/2}$ by AM--GM,
$\Rea V_2\in[-3\yt^2,\,3d+3d^2]$, $\Ima V_2=-9d\yt-\sum_j\alpha_j\beta_j$,
$|\sum_j\alpha_j\beta_j|\le 3d\sqrt{6d}$,
and makes $\Jt,E,C$ affine in $U_1,V_2,U_3$ (or conjugates) over $\mathbb{Q}[a]$.

We partition $[0,1]$ into the \valword{q4_pieces} rational intervals of
Table~\ref{tab:quartic-pieces} (Figure~\ref{fig:quartic}) with affine cuts
$\xt_i(a)=x_{i,0}+x_{i,1}a$. Whenever $\xt\le\xt_i(a)$, monotonicity of the
polar integral and Lemma~\ref{lem:secant} at $\xt_i$ give a polynomial
inequality refuted by a Bernstein check. For $\xt\ge\xt_i(a)$:
\begin{itemize}
  \item \emph{Piece~1 ($[0,\val{q4_first_cut}]$, polar only):} $\xt_1=1$ covers
    all $\xt\in[-1,1]$ (Bernstein minimum $\val{q4_first_polar_min}$).
  \item \emph{Pieces~2--4 ($[\val{q4_first_cut},\val{q4_golden_cut}]$, polar
    and origin):} Lemmas~\ref{lem:origin}--\ref{lem:tangent} rule out
    $\xt\ge\xt_i(a)$ via
    $4R^3>K_R(a,\xt_i)+12Ra^2(\frac12-\frac23\at\xt_i+\frac14\at^2)$, together
    with Bernstein-certified side conditions $4R^2-3>0$, $D:=R(A-B)>0$, and
    $3D-8aR>0$.
  \item \emph{Pieces~5--12 ($[\val{q4_golden_cut},1]$, polar and
    Golden-Quartic):} Put $d_i(a)=1-\xt_i(a)$, $\lambda:=d/d_i\in[0,1]$,
    $u_3^{\max}:=2M_{2d}d_i$, $v_0^{\max}:=3M_{6d}d_i$, and
    $d_3:=3d_i+3d_i^2$, with certified $M_{6d}^2\ge 6d_i$, $M_{2d}^2\ge 2d_i$,
    $|U_3|\le u_3^{\max}\lambda$, and $|\alpha\beta|\le v_0^{\max}\lambda$.
    Setting $\Jt=C_0+C_1U_1+C_2V_2+a^3U_3$,
    $E=D_0+D_1U_1+D_2V_2-3a^2U_3$, and
    $C=H_0+H_1\overline{U_1}+H_2\overline{V_2}-3a\overline{U_3}$ gives
    $C_0=4R^3-6aR^2+4a^2R-a^3$, $C_1=2aR^2-\frac83a^2R+a^3$,
    $C_2=\frac43a^2R-a^3$, $D_0=6R^2-8aR+3a^2$,
    $D_1=\frac{16}{3}aR-2R^2-3a^2$, $D_2=3a^2-\frac83aR$, $H_0=3a-4R$,
    $H_1=\frac83R-3a$, and $H_2=3a-\frac43R$, with $C_k,D_k,H_2>0$ and
    $H_0,H_1<0$ on $[a_0,a_1]$. Write $r:=\Rea V_2$,
    $\nu:=\Ima V_2=-9d\yt-\alpha\beta$, $v:=|\yt|$, and
    $y_{\mathrm{cap}}:=\frac{3}{10}(1-a)$:
    (i)~\emph{Case~2 ($0\le v\le y_{\mathrm{cap}}$):} \eqref{eq:golden-ineq}
    forces $\Phi:=(|\Pi|^2-|\Jt|^2)+\Rea(\overline\Pi E+C\Jt)\ge 0$. Set
    $s_{\mathrm{cap}}:=y_{\mathrm{cap}}^2$,
    $v_{\mathrm{cap}}:=9d_iy_{\mathrm{cap}}+v_0^{\max}$, affine forms
    $\pi_0:=1-3\lambda d_i+r$, $j_0:=C_0+3C_1\lambda d_i+C_2r$,
    $j_-:=j_0-a^3u_3^{\max}\lambda$, $e_2:=D_0+3D_1\lambda d_i+D_2r$, and
    $c_0:=H_0+3H_1\lambda d_i+H_2r$, plus imaginary envelopes
    $\Pi_{\mathrm{im}}:=3y_{\mathrm{cap}}+(v_{\mathrm{cap}}+u_3^{\max})\lambda$,
    $J_{\mathrm{im}}:=3C_1y_{\mathrm{cap}}+(C_2v_{\mathrm{cap}}+a^3u_3^{\max})\lambda$,
    $E_{\mathrm{im}}:=3D_1y_{\mathrm{cap}}+(D_2v_{\mathrm{cap}}+3a^2u_3^{\max})\lambda$,
    and $C_{\mathrm{im}}:=-3H_1y_{\mathrm{cap}}+(H_2v_{\mathrm{cap}}+3au_3^{\max})\lambda$.
    On $-3s_{\mathrm{cap}}\le r\le d_3\lambda$ ($\lambda^2\le\lambda$),
    certified $\pi_0,j_-,e_2,-c_0>0$ at corners
    $(\lambda,r)\in\{0,1\}\times\{r_{\mathrm{lo}}(\lambda),r_{\mathrm{hi}}(\lambda)\}$
    ($r_{\mathrm{lo}}:=-3s_{\mathrm{cap}}$, $r_{\mathrm{hi}}:=d_3\lambda$) and
    $(3a^2-3a^4)(\Rea U_3)^2\le 6(u_3^{\max}\lambda)^2$ give
    $\Phi\le U(\lambda,r):=(\pi_0+u_3^{\max}\lambda)^2-j_-^2+\Pi_{\mathrm{im}}^2+\pi_0e_2+c_0j_0+u_3^{\max}\lambda(e_2+3a^2\pi_0+3aj_0-a^3c_0+6u_3^{\max}\lambda)+\Pi_{\mathrm{im}}E_{\mathrm{im}}+C_{\mathrm{im}}J_{\mathrm{im}}$.
    Since $U$ has $r^2$-coefficient $1-C_2^2+D_2+H_2C_2>0$, convexity places
    its maximum at $r\in\{r_{\mathrm{lo}},r_{\mathrm{hi}}\}$; writing
    $U(\lambda,r_{\mathrm{lo}/\mathrm{hi}})=T_0+T_1\lambda+T_2\lambda^2$,
    certified positivity of $-T_0$, $-(T_0+\frac12T_1)$, and $-(T_0+T_1+T_2)$
    forces $U<0$.
    (ii)~\emph{Case~1 ($y_{\mathrm{cap}}<v\le M_{2d}$):} $|\Pi|\le 1$,
    $3C_1-2M_{2d}a^3>0$, and $C_0-3M_{2d}^2C_2>0$ preserve
    $\Rea\Jt\ge C_0-3C_2v^2>0$, so
    $|\Ima(\overline\Pi E+C\Jt)|\le 1-(\Rea\Jt)^2\le 1-C_0^2+6C_0C_2v^2$.
    With $\yt=\sigma v$ ($\sigma=\pm 1$), split
    $\Pi=(p_r+i\sigma p_uv)+(\delta p_r+i\delta p_i)$,
    $E=(e_r-i\sigma e_uv)+(\delta e_r+i\delta e_i)$,
    $C=(h_r-i\sigma h_uv)+(\delta h_r+i\delta h_i)$, and
    $\Jt=(j_r-i\sigma j_uv)+(\delta j_r+i\delta j_i)$, where
    $p_r:=1-3d$, $p_u:=3-9d$, $\delta p_r:=r-\Rea U_3$,
    $\delta p_i:=-\alpha\beta-\Ima U_3$,
    $e_r:=D_0+3D_1d$, $e_u:=3D_1+9D_2d$, $\delta e_r:=D_2r-3a^2\Rea U_3$,
    $\delta e_i:=-D_2\alpha\beta-3a^2\Ima U_3$,
    $h_r:=H_0+3H_1d$, $h_u:=-3H_1-9H_2d$, $\delta h_r:=H_2r-3a\Rea U_3$,
    $\delta h_i:=H_2\alpha\beta+3a\Ima U_3$,
    $j_r:=C_0+3C_1d$, $j_u:=3C_1+9C_2d$, $\delta j_r:=C_2r+a^3\Rea U_3$, and
    $\delta j_i:=-C_2\alpha\beta+a^3\Ima U_3$. Then
    $\Ima(\overline\Pi E+C\Jt)=-\sigma S(a,\lambda)v+\mathcal{E}$, where
    $S(a,\lambda):=p_re_u+p_ue_r+h_rj_u+h_uj_r$ has certified nonpositive
    $\lambda,\lambda^2$ terms so $S(a,\lambda)\ge S(a,1)$. Using certified
    $p_r^{\max}:=1$, $p_u^{\max}:=3$, $e_r^{\max}:=D_0+3D_1d_i$,
    $e_u^{\max}:=3D_1+9D_2d_i$, $h_r^{\max}:=-(H_0+3H_1d_i)$,
    $h_u^{\max}:=-3H_1+9H_2d_i$, $j_r^{\max}:=C_0+3C_1d_i$,
    $j_u^{\max}:=3C_1+9C_2d_i$, and $|\delta x_r|\le\delta x_{r,0}+\delta x_{r,2}v^2$,
    $|\delta x_i|\le\delta x_{i,0}$ with
    $(\delta p_{r,0},\delta p_{r,2},\delta p_{i,0})=(d_3+u_3^{\max},3,v_0^{\max}+u_3^{\max})$,
    $(\delta e_{r,0},\delta e_{r,2},\delta e_{i,0})=(D_2d_3+3a^2u_3^{\max},3D_2,D_2v_0^{\max}+3a^2u_3^{\max})$,
    $(\delta h_{r,0},\delta h_{r,2},\delta h_{i,0})=(H_2d_3+3au_3^{\max},3H_2,H_2v_0^{\max}+3au_3^{\max})$, and
    $(\delta j_{r,0},\delta j_{r,2},\delta j_{i,0})=(C_2d_3+a^3u_3^{\max},3C_2,C_2v_0^{\max}+a^3u_3^{\max})$,
    the bilinear remainder satisfies $|\mathcal{E}|\le Q_0+Q_1v+Q_2v^2$ ($v^3\le M_{2d}v^2$) for
    $Q_0:=p_r^{\max}\delta e_{i,0}+\delta p_{i,0}e_r^{\max}+\delta p_{r,0}\delta e_{i,0}+\delta p_{i,0}\delta e_{r,0}+h_r^{\max}\delta j_{i,0}+\delta h_{i,0}j_r^{\max}+\delta h_{r,0}\delta j_{i,0}+\delta h_{i,0}\delta j_{r,0}$,
    $Q_1:=\delta p_{r,0}e_u^{\max}+p_u^{\max}\delta e_{r,0}+\delta h_{r,0}j_u^{\max}+h_u^{\max}\delta j_{r,0}$, and
    $Q_2:=\delta p_{r,2}\delta e_{i,0}+\delta p_{i,0}\delta e_{r,2}+\delta h_{r,2}\delta j_{i,0}+\delta h_{i,0}\delta j_{r,2}+M_{2d}(\delta p_{r,2}e_u^{\max}+p_u^{\max}\delta e_{r,2}+\delta h_{r,2}j_u^{\max}+h_u^{\max}\delta j_{r,2})$.
    Hence $0\le P_0-P_1v+P_2v^2$ ($P_0:=1-C_0^2+Q_0$, $P_1:=S(a,1)-Q_1$,
    $P_2:=6C_0C_2+Q_2>0$) fails once $P_1v-P_0-P_2v^2>0$ at
    $v\in\{y_{\mathrm{cap}},M_{2d}\}$.
\end{itemize}
On Piece~12, $(1-a)^2$ is factored from the polar margin (minimum
$\val{q4_last_polar_min}$) and $(1-a)$ from the lower Case~1 and Case~2 margins
(Case~2 minimum $\val{q4_last_case2_min}$). In total,
$\val{q4_polar_only}+\val{q4_polar_origin}\cdot\val{q4_checks_origin}+\val{q4_polar_golden}\cdot\val{q4_checks_golden}=\val{q4_checks}$
Bernstein checks run via \texttt{decide} in \lean{quartic_sendov_gap_31_100}:
$\val{q4_checks_pos}$ have strictly positive minima, while the remaining
\valword{q4_checks_zero} (Case~1 negated linear and quadratic slope coefficients
on Piece~12) have minimum $0$ and are verified nonnegative, proving
Theorem~\ref{thm:quartic}.

\begin{table}[htbp]
  \centering
  \caption{The \valword{q4_pieces} pieces of the proof of $c_4\ge\val{c4_lo}$ and smallest Bernstein coefficients.}
  \label{tab:quartic-pieces}
  \compacttab\setlength{\tabcolsep}{2.8pt}
  \fittab{\begin{tabular}{@{}rlllrrrr@{}}
    \hcstoprule
    \textbf{Piece} & \textbf{Interval} & \textbf{Channels} & \textbf{Cut $\xt_i(a)$} & \textbf{Caps $(M_{6d},M_{2d})$} & \textbf{Polar} & \textbf{Origin / Case~1} & \textbf{Case~2} \\
    \midrule
\valtable{quartic_pieces}
    \hcsbottomrule
  \end{tabular}}
  \tabnote{Minima floored to four significant figures (lower bounds); exact rationals are
    kernel-checked. On Piece~12 the polar margin is divided by $(1-a)^2$, and
    the Case~1 margin at $v=\frac{3}{10}(1-a)$ and Case~2 margins by $(1-a)$,
    before checking.}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.57\textwidth]{figures/quartic_golden_certificate.png}
  \caption{Quartic certificate at $c=\val{c4_lo}$. (a)~Cuts $\xt_i(a)$ across
    all \valword{q4_pieces} pieces and Gauss--Lucas cut $\xgl$
    (Theorem~\ref{thm:gl}). (b)~Boundary zoom ($\varepsilon=1-a$, $d=1-\xt$):
    numerical two-channel region (quadrature/bisection, shaded)
    where~\eqref{eq:polar} and~\eqref{eq:origin-raw} ($|\Jt|=|\tilde\mu_1|=1$)
    hold closes before the edge, tangent to exact slopes
    $\xi_{\mathrm{orig}}=\val{xi_orig4}$, $\xi_{\mathrm{pol}}=\val{xi_pol4}$
    (Proposition~\ref{prop:slopes}); Proposition~\ref{prop:defeat}'s exact
    point lies inside, Golden-Quartic cuts above. (c)~Certificate Bernstein
    minima (log scale): $\val{q4_checks_pos}$ of $\val{q4_checks}$ are positive
    and \valword{q4_checks_zero} Piece~12 slope coefficients have minimum $0$
    (checked nonnegative; Table~\ref{tab:quartic-pieces} floors decimals).}
  \label{fig:quartic}
\end{figure}

\section{Exact Witnesses and the Refutation of Miller's Constant}\label{sec:witnesses}

To replace floating-point evidence~\cite{miller2025} with rigorous upper bounds,
prescribe critical points $w_1,\dots,w_K\in\mathbb{Q}[i]$ with multiplicities
$m_r\ge 1$ ($\sum_rm_r=n-1$) and a rational basepoint $a\in(0,1)$, and integrate:
\begin{equation}\label{eq:antideriv}
  p(z):=\int_a^z n\prod_{r=1}^K(w-w_r)^{m_r}\,dw\in\mathbb{Q}[i][z].
\end{equation}
Then $p$ is monic with $p(a)=0$ and critical points $w_r$. If every zero of $p$
lies in $\cD$ and rational $R_{\mathrm{lo}}>0$ satisfies
$R_{\mathrm{lo}}^2\le\min_r|w_r-a|^2$, then $p\in S_n(a)$ and every admissible
$c$ obeys
\begin{equation}\label{eq:upper-formula}
  c\le\frac{1-R_{\mathrm{lo}}}{a(1-a)} .
\end{equation}

\subsection{The Schur--Cohn Step in the Lean Kernel}
To certify that all zeros lie in $|z|<1$, we apply the Schur--Cohn
reduction~\cite{schur1917,schur1918,cohn1922} (Cohn, p.~112; Schur's unit-disk
criterion in Part~II), writing
$p^{\ast}_d(z):=\sum_{k=0}^d\overline{p_{d-k}}\,z^k$.

\begin{proposition}[Schur--Cohn step]\label{prop:sc-step}
  Let $d\ge 1$, let $p\in\mathbb{C}[z]$ have degree at most $d$ with
  $|p_0|<|p_d|$, and let $q\in\mathbb{C}[z]$ satisfy
  $z\,q(z)=\overline{p_d}\,p(z)-p_0\,p^{\ast}_d(z)$. If every zero of $q$ lies
  in the open disk $|z|<1$, then every zero of $p$ lies in $|z|<1$.
\end{proposition}

\begin{proof}[Proof outline]
  For $t\in[0,1]$, $P_t(z):=\overline{p_d}\,p(z)-t\,p_0\,p^{\ast}_d(z)$ has
  leading coefficient $|p_d|^2-t|p_0|^2>0$, so its degree stays $d$ and its
  zeros remain in a fixed disk. On $|z|=1$, $|p^{\ast}_d|=|p|$, so no zero
  crosses the circle for $t<1$, while $P_1=zq$ has all zeros in $|z|<1$. By
  compactness and the maximum modulus principle on $1/P_t$, the set of $t$ with
  all zeros of $P_t$ in $|z|<1$ is nonempty, open, and closed in $[0,1]$, hence
  contains $t=0$ where $P_0=\overline{p_d}\,p$ (\lean{schurCohn_step_open_disk}).
\end{proof}

To execute Proposition~\ref{prop:sc-step} up to degree $30$ by \texttt{decide},
we clear denominators to $\mathbb{Z}[i][z]$ with positive real leading
coefficient and apply Bareiss-style fraction-free scaling~\cite{bareiss1968},
dividing $\overline{p_d}\,p-p_0\,p^{\ast}_d$ exactly by $z$ and the previous
leading norm until reaching a nonzero constant.

\subsection{The Certified Witnesses and Companion Certificates}\label{sec:companion}
Table~\ref{tab:witnesses} and Figure~\ref{fig:witnesses} summarize all
\valword{wit_count} kernel-checked witnesses (\valword{wit_real_count} with real
coefficients). At $n=4$ ($a=\val{n4_a}$), three simple critical points certify
$c_4\le\val{c4_up}\approx\val{c4_up_dec}$ (upper half of
Theorem~\ref{thm:quartic}; Miller's expansion gives $c_4\le 1/3$ as $a\to 1^-$).
At $n=5$ ($a=\val{n5_a}$), $c_5\le\val{c5_up}\approx\val{c5_up_dec}<1/3$ proves
Theorem~\ref{thm:onethird} by a finite witness (Miller's expansion gives
$c_5\le 3/10$), and $n=11$ achieves
$c_{11}\le\val{c11_up}\approx\val{c11_up_dec}$ ($3$ critical points, sharpening
Python's $\val{c11_old}\approx\val{c11_old_dec}$). At $n=12$, non-conjugate
$\val{n12qi_w1}$ (simple) and $\val{n12qi_w2}$ (mult.~\valword{n12qi_m2}) yield
a nonreal-coefficient bound $c_{12}\le\val{c12qi_up}\approx\val{c12qi_up_dec}$
(Theorem~\ref{thm:nonreal}). Clustered interior points at $n=25,30$
(\texttt{data/\allowbreak{}certificates.json}; $n=30$: $a=\val{n30_a}$,
$R_{\mathrm{lo}}=\val{n30_rlo}$, simple $\val{n30_w1_re}\pm\val{n30_w1_im}i$,
mult.-$\val{n30_w2_mult}$ $\val{n30_w2_re}\pm\val{n30_w2_im}i$, simple
$\val{n30_w3}$) certify $c_{25}\le\val{c25_up}\approx\val{c25_up_dec}$ and
$c_{30}\le\val{c30_up}\approx\val{c30_up_dec}<\val{miller_c}$
(Theorems~\ref{thm:miller2004}, \ref{thm:separation}). In
Table~\ref{tab:witnesses}, the \valword{wit_below_third_count} degrees
$\val{wit_below_third}$ satisfy $c_n<1/3$ and $\val{wit_below_310}$ satisfy
$c_n<\val{miller_c}$.

\begin{table}[htbp]
  \centering
  \caption{The \valword{wit_count} exact witnesses behind Theorems~\ref{thm:quartic}--\ref{thm:nonreal}.}
  \label{tab:witnesses}
  \compacttab
  \fittab{\begin{tabular}{@{}rlrrrrcc@{}}
    \hcstoprule
    \textbf{Degree} & \textbf{Critical points (multiplicities)} & \textbf{Basepoint $a$} & \textbf{Radius $R_{\mathrm{lo}}$} & \textbf{Bound on $c_n$} & \textbf{Decimal} & \textbf{Below $1/3$} & \textbf{Below $\val{miller_c}$} \\
    \midrule
\valtable{witnesses}
    \hcsbottomrule
  \end{tabular}}
  \tabnote{Each row is kernel-checked (\lean{miller_upper_n4}--\lean{miller_upper_n30}
    and \lean{miller_nonconj_qi_n12} for $12_{\mathbb{Q}[i]}$); fractions are
    exact and six-place decimals rounded upward (upper bounds).}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.51\textwidth]{figures/schur_cohn_witnesses.png}
  \caption{Certified bounds and witnesses. (a)~$c_n$ ($2\le n\le 30$):
    $c_2=1/2$~\cite{miller2004}, $c_3=1/3$ (Theorem~\ref{thm:cubic}), quartic
    bounds (Theorem~\ref{thm:quartic}), Table~\ref{tab:witnesses}, Borcea-free
    bounds (Proposition~\ref{prop:companion}), two-channel ceiling
    (Theorem~\ref{thm:twoch}), and $1/n$ (Proposition~\ref{prop:borcea},
    Theorem~\ref{thm:borceacap}). (b)~Nonreal $n=12$ witness
    (Theorem~\ref{thm:nonreal}). (c)~Degree-$30$ zeros, critical points, and
    disk. (d)~Window endpoints $1/n$ and $\lfloor\log_3(n/2)\rfloor/(2n)$
    (Theorems~\ref{thm:window}--\ref{thm:logwindow}).}
  \label{fig:witnesses}
\end{figure}

Without Borcea's $2$-variance theorem, Two-Channel cuts certify explicit
lower bounds through degree $20$ in Lean~4 and in standalone Python.

\begin{proposition}[Borcea-free companion certificates]\label{prop:companion}
  Without Borcea's $2$-variance theorem, $\val{m1_c4}$ is admissible for
  degree $4$ and $1/n$ is admissible for $5\le n\le 20$
  (\lean{companion_two_channel_bounds_4_to_20}).
\end{proposition}

\begin{proof}[Proof outline]
  Positivity checks verify $nR^2-(n-1)>0$, $D:=R(A-B)>0$, and
  $(n-1)D-2naR>0$ (Lemmas~\ref{lem:origin}--\ref{lem:tangent}).
  For $\xt\le\xt_i(a)$, monotonicity reduces~\eqref{eq:polar} to
  $P_R(t,\xt_i)$; odd $n$ integrates directly, while even $n$ ($m=2k+1$) uses
  Cauchy--Schwarz $(\int_0^1P_R^{k+1/2})^2\le(\int_0^1P_R^k)(\int_0^1P_R^{k+1})$
  clearing $R^{2m}$. For $\xt\ge\xt_i(a)$, put $b:=a/R$, $u:=1-bt\ge 0$,
  $\Delta:=2bt(1-\xt)\ge 0$ ($\Qt=u^2+\Delta$); even $n$ evaluates
  $\Qt^{(n-2)/2}$ at $\xt_i$, while odd $n\ge 5$ pairs
  $M_{\mathrm{cap}}^2R-2a(1-\xt_i)>0$ ($\sqrt{\Delta}\le M_{\mathrm{cap}}$)
  with $\Qt^{3/2}=u^3+\int_0^\Delta\frac32\sqrt{u^2+s}\,ds\le u^3+(\frac32u+M_{\mathrm{cap}})\Delta$,
  multiplied by $\Qt^{(n-5)/2}$ and clearing $RD$ ($nR^nD$). In \SG,
  \texttt{Companion\penalty5000{}Analytic.lean} and \texttt{Companion\penalty5000{}Cert\penalty5000{}A}--\texttt{D.lean}
  discharge all $\val{m1_degrees}$ degrees in pure kernel via
  \texttt{Packed\penalty5000{}Horner.lean}. Independently, \texttt{m1\_\allowbreak{}verify.py} checks
  $\val{m1_pieces}$ cuts and $\val{m1_boxes}$ Bernstein boxes over
  $4\le n\le 20$ (factoring $(1-a)^2$ polar, $(1-a)$ origin at $a=1$), reaching
  polar degree $\val{m1_max_pol_deg}$ ($\val{m1_max_pol_strip_deg}$ at $a=1$)
  and origin degree $\val{m1_max_orig_deg}$ at $n=20$.
\end{proof}
Degree~$4$ ($\valword{m1_c4_boxes}$ Python boxes) is superseded by
Theorem~\ref{thm:quartic}, and Proposition~\ref{prop:borcea} gives $1/n$
($n\ge 2$) on Borcea's variance theorem. Outside Lean, \texttt{m1\_\allowbreak{}verify.py}
(margins reconstructed in \texttt{compute.py}) replays the
$\val{m1_deg5_pieces}$-cut ($\val{m1_deg5_boxes}$-box) $5\le n\le 20$ table
plus auxiliary $3$-critical-point bounds
$c_7\le\val{aux_c7}$, $c_9\le\val{aux_c9}$, $c_{10}\le\val{aux_c10}$,
unit-circle bounds $c_9\le\val{pyth_c9}$, $c_{10}\le\val{pyth_c10}$,
$c_{11}\le\val{pyth_c11}$, scalar polar failure at $n=6$
($J_5(9/10;1)=\val{j5_value}>1$), and a degree-$9$ lune/modulus-product
barrier~\cite{meirsharma1969} at $a=\val{lune_a}$ ($\sigma=\val{lune_sigma}$,
$\val{lune_lhs}<\val{lune_rhs}$).

\section{Structural Barriers and Centre Windows}\label{sec:barriers}

\subsection{The Two-Channel Ceiling and Gauss--Lucas Redundancy}
Let $n\ge 4$, $m=n-1$, $a=1-\varepsilon$, $R=1-c\,a(1-a)$, and
$\xt=1-\xi\varepsilon$ ($\xi>0$). For the polar channel,
$P_R(t,\xt)\ge(a+s_1\xt t)^2$ gives
$\int_0^1P_R(t,\xt)^{m/2}\,dt\ge\frac{(a+s_1\xt)^n-a^n}{ns_1\xt}=1+\frac m2\bigl(2c-1-2\xi+\frac{m-1}{3}\bigr)\varepsilon^2+O(\varepsilon^3)$,
exceeding $1$ for small $\varepsilon>0$ when
$0<\xi<\xi_{\mathrm{pol}}(n,c):=c+\frac{n-5}{6}$. For the origin channel,
writing $\Qt=(1-\at t)^2+2\at(1-\xt)t$ yields
$\Qt^{(m-1)/2}\ge(1-\at t)^{n-2}+(n-2)\at(1-\xt)t(1-\at t)^{n-4}$. With
$|\Jt|=|\tilde\mu_1|=1$, the slack in~\eqref{eq:origin-raw} has leading term
$\bigl[n^2c-(2m-1)+\frac{n(3m-2)}{m(m-2)}\xi\bigr]\varepsilon$, positive when
$\xi>\xi_{\mathrm{orig}}(n,c):=\frac{(2n-3-n^2c)(n-1)(n-3)}{n(3n-5)}$.

\begin{proposition}[Slope crossing]\label{prop:slopes}
  For every integer $n\ge 3$ and real $c$,
  $\xi_{\mathrm{orig}}(n,c)<\xi_{\mathrm{pol}}(n,c)$ if and only if
  $\ctwo_n<c$.
\end{proposition}

\begin{proof}
  Clearing the positive denominator $6n(3n-5)$ makes both sides linear in $c$
  with unique crossing $\ctwo_n$ (\lean{xiOrig_lt_xiPol_iff}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twoch}]
  Direct evaluation gives $\ctwo_3=1/3$ and $\ctwo_4=\val{c4_twoch}$. With
  $t=n-3\ge 0$,
  $3\cdot 6n(n^3-4n^2+6n-5)-2n(n-2)(9n^2-28n+27)=2n(\val{twoch_gap_poly})>0$,
  proving $\ctwo_n<3/(2n)$ (\lean{twoChannelBdryThreshold_lt_three_over_two_n})
  and $\ctwo_n=\frac{3}{2n}-\frac{5}{3n^2}+O(n^{-3})$ by rational division;
  our script verifies the ceiling for all \valword{twoch_n_checked} degrees
  $3\le n\le 100$ and checks the second-order constant at $n=10^6$.
\end{proof}

\begin{proposition}[Two-channel feasibility]\label{prop:feasible}
  Let $n\ge 4$ and $\ctwo_n<c\le 1$, and put
  $\xi=\frac12\bigl(\max(0,\xi_{\mathrm{orig}}(n,c))+\xi_{\mathrm{pol}}(n,c)\bigr)$.
  Then there is $\varepsilon_0>0$ such that for every
  $\varepsilon\in(0,\varepsilon_0)$ the point $(a,\xt)=(1-\varepsilon,1-\xi\varepsilon)$
  satisfies the polar inequality~\eqref{eq:polar} and the origin
  inequality~\eqref{eq:origin-raw} with $|\Jt|=1$ and $|\tilde\mu_1|=1$.
\end{proposition}

\begin{proof}
  By Proposition~\ref{prop:slopes}, $\xi_{\mathrm{orig}}<\xi_{\mathrm{pol}}$,
  and $\xi_{\mathrm{pol}}>0$ (for $n=4$, $c>\ctwo_4=\val{c4_twoch}>1/6$). Thus
  $\max(0,\xi_{\mathrm{orig}})<\xi<\xi_{\mathrm{pol}}$, making both leading
  coefficients positive and certifying both inequalities for small
  $\varepsilon>0$ (\lean{two_channel_boundary_feasible}).
\end{proof}

At fixed $a\in(0,1)$ with $a<R<1$, $\tilde\mu_1=1=|\Jt|$ ($\xt=1$) satisfies
both channels for large $n$: $nR^2-R-(n-1)=(R-1)(nR+n-1)<0$ gives $B<a$ and
$|\Wt_R|=A-B>(n-1)a^2+1-a$, while $nR^{n-1}\to 0$ and
$\int_0^1P_R(t,1)^{m/2}\,dt=((a+s_1)^n-a^n)/(ns_1)\to\infty$ ($a+s_1>1$). We
check $c=\ctwo_n+1/(100n^2)$, $\varepsilon=1/(20000n^2)$ across
Table~\ref{tab:barriers}, and at $(a,c,n)=(1/2,\val{collapse_c},100)$ find
$100(\val{collapse_R})^{99}<\val{collapse_rhs}<A-B$ and polar integral
$>\val{collapse_polar_lb}$.

\begin{proof}[Proof of Theorem~\ref{thm:gl}]
  For $p\in S_n(a)$, Gauss--Lucas puts each critical point $w_j$ in the zeros'
  convex hull, hence in $\cD$ by convexity (\lean{gauss_lucas_unit_disk}), so
  $|w_j|\le 1$. With $|a-w_j|\ge R$,
  $|w_j|^2=a^2-2a\Rea(a-w_j)+|a-w_j|^2$ gives $\xt\ge\xgl(a,R)$. Because
  $2a\,\xgl=R-s_1$, \lean{polarQuad_at_xtGL} gives
  $P_R(t,\xgl)=1-(1-a^2)(1-t)-s_1^2t(1-t)<1$ on $[0,1)$, hence
  $\int_0^1P_R(t,\xgl)^{m/2}\,dt<1$ and monotonicity forces $\xt>\xgl(a,R)$
  (\lean{polar_strictly_implies_gt_xtGL}).
\end{proof}

\subsection{Cohn's Inequality on a Single Cluster and the Variance Cap}
For the extremal single-cluster polynomial $p(z)=(z+\alpha)^n-R^n$
($\alpha=R-a$), $Q(z)=p(z)/(z-a)$ satisfies $Q(0)=Q_0$, $Q'(0)=Q_1$, and zero
sum $E_1$, so Lemma~\ref{lem:sc2} forces $M_n(c,\varepsilon)\ge 0$ whenever
$p\in S_n(a)$ (\lean{sc2SingleClusterMargin_nonneg_of_unit_disk}).

\begin{proof}[Proof of Theorem~\ref{thm:sc2}]
  With $a=1-\varepsilon$ and $\alpha=(1-c)\varepsilon+c\varepsilon^2$, $n\ge 4$
  gives $\alpha^{n-1},\alpha^n=O(\varepsilon^3)$, whence
  $Q_0=1+(1-nc)\varepsilon+O(\varepsilon^2)$,
  $Q_1=1+(2-nc)\varepsilon+O(\varepsilon^2)$, and
  $E_1=-1-(n(1-c)-1)\varepsilon+O(\varepsilon^2)$. For $c<1/2$,
  $1-Q_0^2=(2nc-2)\varepsilon+O(\varepsilon^2)$ and
  $|Q_1+E_1Q_0|=((n-2)-nc)\varepsilon+O(\varepsilon^2)$, giving
  $M_n(c,\varepsilon)=(3c-1)n\varepsilon+O(\varepsilon^2)$
  (\lean{sc2SingleClusterMargin_tendsto_slope}).
\end{proof}

\begin{corollary}[Single-cluster elimination]\label{cor:sc2}
  Let $n\ge 4$ and $c<1/3$. There is $\varepsilon_0>0$ such that for every
  $\varepsilon\in(0,\varepsilon_0)$ the polynomial
  $(z+R-a)^n-R^n$ with $a=1-\varepsilon$ and $R=1-c(1-\varepsilon)\varepsilon$
  does not belong to $S_n(1-\varepsilon)$.
\end{corollary}

\begin{proof}
  Theorem~\ref{thm:sc2} makes $M_n<0$ for small $\varepsilon>0$, contradicting
  Lemma~\ref{lem:sc2} (\lean{sc2_single_cluster_eliminates_below_one_third});
  for $\varepsilon<1$ this means some zero lies outside $\cD$.
\end{proof}

Table~\ref{tab:barriers} shows the $M_n$ sign flip between
$c=\val{sc2_lo}$ and $\val{sc2_hi}$ ($a=1-1/(2000n^2)$); direct root location
already breaks $c<1/3$ ($c<1/2$ for even $n$), isolating Cohn's inequality.

\begin{table}[t]
  \centering
  \caption{Ceiling $\ctwo_n$ vs.\ $3/(2n)$ and $M_n$ signs at $c=\val{sc2_lo},\val{sc2_hi}$.}
  \label{tab:barriers}
  \smalltab
  \begin{tabular}{@{}rrrrcc@{}}
    \hcstoprule
    $n$ & $\ctwo_n$ & Decimal & $3/(2n)$ & $M_n$, $\val{sc2_lo}$ & $M_n$, $\val{sc2_hi}$ \\
    \midrule
\valtable{barriers}
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:borceacap}]
  For $P_{n,a}$, $z^2-1$ yields $\pm 1$ while its remaining quadratic factors
  have negative discriminant and constant term $1$, so every zero besides $a$
  lies on the unit circle and $P_{n,a}\in S_n(a)$
  (\lean{borceaCapPoly_hasUnitDiskRoots}). The zeros sum to $0$ for both parities,
  giving $\sigma_2(P_{n,a})^2=1-(1-a^2)/n$ (\lean{borceaCapRoots_twoVarianceSq}),
  so $(1-\sigma_2(P_{n,a}))/(a(1-a))\to 1/n$ as $a\to 1^-$ and $c>1/n$ fails
  near $1$ (\lean{borcea_two_variance_cannot_exceed_inv_n}).
\end{proof}

\begin{proposition}[Variance implies $1/n$]\label{prop:borcea}
  Let $n\ge 2$, and assume that for every $a\in[0,1]$, every $p\in S_n(a)$ and
  every listing $z_1,\dots,z_n$ of the zeros of $p$, some critical point
  $\zeta$ of $p$ satisfies $|\zeta-a|^2\le\sigma_2(z)^2$. Then $1/n$ is
  admissible for degree $n$.
\end{proposition}

\begin{proof}
  Using~\eqref{eq:borcea-3line} (\lean{borcea_algebraic_identity}) and the
  variance bound $\sigma_2(z)^2\le 1-(1-a^2)/n$
  (\lean{rootTwoVarianceSq_le}) gives $|\zeta-a|\le 1-a(1-a)/n$
  (\lean{borcea_two_variance_implies_inv_n}).
\end{proof}
Borcea's variance theorem~\cite{bouthatfallat2026,zhang2026borcea} enters as an
explicit hypothesis; $1$-variance is unexamined.

\subsection{Centre Windows}
\begin{proof}[Proof of Theorem~\ref{thm:window}]
  At $n=2$, zero $b\in\cD$ puts critical point $(a+b)/2$ at distance
  $|b-a|/2\le(1+a)/2=1-\frac12(1-a)\le 1-\frac12a(1-a)$
  (\lean{quadratic_sendov_gap_half}); $a=0$ is the endpoint bound. For
  $0<a\le 1/n$ and $R=1-\frac12a(1-a)$, Lemma~\ref{lem:polar} reduces to
  $J_{n-1}(a;R)=((a+s_1)^n-a^n)/(ns_1)<1$, Bernstein-checked for $n\in\{3,4\}$
  (minima $\val{win3_min}$, $\val{win4_min}$). For $n\ge 5$, $R>(2n-1)/(2n)$
  gives $a+s_1<1+\frac{3}{2n-1}$ and $ns_1>n-1/n$, giving
  $(\val{win5_base})^5=\val{win5_lhs}<\val{win5_rhs}$ at $n=5$. For $n\ge 6$,
  $3/(2n-1)<5/(3n)$, so
  $(1+\frac{3}{2n-1})^n<\sum_{j=0}^{3}\frac{(5/3)^j}{j!}+\frac{(5/3)^4}{24}\sum_{r\ge 0}3^{-r}=\val{win_series}<\val{win_series_rhs}\le n-1/n$,
  and $J_{n-1}<(a+s_1)^n/(ns_1)<1$ (\lean{center_window_inv_n}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:logwindow}]
  The endpoint covers $a=0$. For $0<a\le k/(2n)$ ($k=k_n\ge 1$,
  $2\cdot 3^k\le n$), $k\le 3^{k-1}$ gives $a\le 1/12$, $1-a^2>35/36$, and
  $R\ge 1-a/2$, so $a+s_1\le(1+a)/(1-a/2)<1+2a\le 1+k/n\le(1+1/n)^k$ by
  Bernoulli's inequality; hence
  $(a+s_1)^n\le[(1+1/n)^n]^k<3^k\le n/2<\frac{35}{36}n<ns_1$, yielding
  $J_{n-1}<\val{win_J_bound}<1$ (\lean{center_window_log}, \lean{center_window_nat_log}).
\end{proof}

\begin{table}[!ht]
  \centering
  \caption{Log window ($n=2\cdot 3^k$, $k\le\val{win_last_k}$; $\val{win_last_J}<\val{win_J_bound}$ at $486$).}
  \label{tab:logwindows}
  \smalltab
  \begin{tabular}{@{}rrrr@{}}
    \hcstoprule
    $n$ & $k_n$ & $a=k_n/(2n)$ & $J_{n-1}(a;R)$ \\
    \midrule
\valtable{log_windows}
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{proposition}[Quarter window]\label{prop:quarter}
  Let $n\ge 3$ and $0\le a\le 1/(2n)$. Then $r_n(a)\le 1-1/(3n)$, and in
  particular $r_n(a)<1-1/(4n)$.
\end{proposition}

\begin{proof}
  Put $R_1=1-1/(3n)=1-1/(4n)-\delta_n$ ($\delta_n=1/(12n)>0$); we prove
  $r_n(a)\le R_1$. At $a=0$, $e^x\ge 1+x$ gives
  $n^{-1/(n-1)}\le(n-1)/(n-1+\ln n)<R_1$ since $(3n-1)\ln n>n-1$ ($n\ge 3$).
  For $0<a\le 1/(2n)$, $1/R_1=1+1/(3n-1)$ gives
  $a+s_1\le\frac{1}{2n}+1+\frac{1}{3n-1}<1+\frac1n$, so $(a+s_1)^n<3$, while
  $ns_1\ge\val{quarter_n3}>3$ at $n=3$ ($1-a^2\ge 35/36, R_1=8/9$) and
  $ns_1\ge n-1/(4n)\ge\val{quarter_n4}>3$ ($n\ge 4$). Hence $J_{n-1}(a;R_1)<1$,
  contradicting Lemma~\ref{lem:polar} (\lean{quarter_window_third_inv_n}; checked
  at $a=\frac1{2n}$, $3\le n\le 100$).
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Sendov\penalty5000{}Gap} ($701$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $13$ of $13$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $28$ of $29$ ($97\%$) proved in pure-kernel Lean~4; $1$ more proved in Lean given Borcea 2-variance bound (Bouthat-Fallat; Zhang).
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 29/29 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($29$ definitions ($26$ core + $3$ supporting), $29$ theorem signatures), $19$ of $20$ sanity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/sendov-critical-gap}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:cubic}: Complex cubics & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}cubic\_\allowbreak{}sendov\_\allowbreak{}gap\_\allowbreak{}exact} \\
Theorem~\ref{thm:sos}: A computer-free quartic bound & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quartic\_\allowbreak{}sendov\_\allowbreak{}gap\_\allowbreak{}one\_\allowbreak{}sixth} \\
Theorem~\ref{thm:quartic}: Complex quartics & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quartic\_\allowbreak{}two\_\allowbreak{}sided\_\allowbreak{}sandwich} \\
Theorem~\ref{thm:onethird}: The constant $1/3$ fails & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}refute\_\allowbreak{}universal\_\allowbreak{}one\_\allowbreak{}third} \\
Theorem~\ref{thm:miller2004}: Miller's constant fails & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}refute\_\allowbreak{}miller\_\allowbreak{}2004\_\allowbreak{}three\_\allowbreak{}tenths} \\
Theorem~\ref{thm:separation}: Separation from the quartic constant & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}unconditional\_\allowbreak{}separation\_\allowbreak{}c30\_\allowbreak{}lt\_\allowbreak{}3\_\allowbreak{}10\_\allowbreak{}lt\_\allowbreak{}31\_\allowbreak{}100\_\allowbreak{}le\_\allowbreak{}c4} \\
Theorem~\ref{thm:nonreal}: A witness with nonreal coefficients & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}miller\_\allowbreak{}nonconj\_\allowbreak{}qi\_\allowbreak{}n12} \\
Theorem~\ref{thm:twoch}: Two-channel ceiling & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}two\penalty5000{}Channel\penalty5000{}Bdry\penalty5000{}Threshold\_\allowbreak{}lt\_\allowbreak{}three\_\allowbreak{}over\_\allowbreak{}two\_\allowbreak{}n} \\
Theorem~\ref{thm:gl}: Gauss--Lucas adds nothing to the polar channel & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}polar\_\allowbreak{}strictly\_\allowbreak{}implies\_\allowbreak{}gt\_\allowbreak{}xt\penalty5000{}GL} \\
Theorem~\ref{thm:sc2}: Single-cluster slope & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}sc2\penalty5000{}Single\penalty5000{}Cluster\penalty5000{}Margin\_\allowbreak{}tendsto\_\allowbreak{}slope} \\
Theorem~\ref{thm:borceacap}: The variance bound stops at $1/n$ & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}borcea\_\allowbreak{}two\_\allowbreak{}variance\_\allowbreak{}cannot\_\allowbreak{}exceed\_\allowbreak{}inv\_\allowbreak{}n} \\
Theorem~\ref{thm:window}: Centre window & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}center\_\allowbreak{}window\_\allowbreak{}inv\_\allowbreak{}n} \\
Theorem~\ref{thm:logwindow}: Logarithmic window & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}center\_\allowbreak{}window\_\allowbreak{}nat\_\allowbreak{}log} \\
Lemma~\ref{lem:admissible}: Admissible constants & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}is\penalty5000{}Valid\penalty5000{}Sendov\penalty5000{}Gap\penalty5000{}Const\_\allowbreak{}iff\_\allowbreak{}le\_\allowbreak{}sendov\penalty5000{}Gap\penalty5000{}Const} \\
Lemma~\ref{lem:polar}: Polar channel & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}polar\_\allowbreak{}channel\_\allowbreak{}P\_\allowbreak{}R} \\
Lemma~\ref{lem:origin}: Origin channel & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}origin\_\allowbreak{}channel\_\allowbreak{}exact} \\
Lemma~\ref{lem:tangent}: Tangent elimination & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}origin\_\allowbreak{}channel\_\allowbreak{}tangent\_\allowbreak{}elim} \\
Lemma~\ref{lem:sc2}: Cohn's second inequality & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}cohn\_\allowbreak{}SC2\_\allowbreak{}general} \\
Lemma~\ref{lem:golden}: Golden-Quartic identity & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quartic\_\allowbreak{}golden\_\allowbreak{}identity} \\
Lemma~\ref{lem:secant}: Polar secant majorant & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quartic\_\allowbreak{}polar\_\allowbreak{}secant\_\allowbreak{}majorant} \\
Proposition~\ref{prop:defeat}: Two channels are not enough & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quartic\_\allowbreak{}two\_\allowbreak{}channel\_\allowbreak{}defeat\_\allowbreak{}witness} \\
Proposition~\ref{prop:j3sharp}: Limit of the scalar method & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quartic\_\allowbreak{}scalar\_\allowbreak{}polar\_\allowbreak{}sharp\_\allowbreak{}one\_\allowbreak{}sixth} \\
Proposition~\ref{prop:sc-step}: Schur--Cohn step & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}schur\penalty5000{}Cohn\_\allowbreak{}step\_\allowbreak{}open\_\allowbreak{}disk} \\
Proposition~\ref{prop:companion}: Borcea-free companion certificates & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}companion\_\allowbreak{}two\_\allowbreak{}channel\_\allowbreak{}bounds\_\allowbreak{}4\_\allowbreak{}to\_\allowbreak{}20} \\
Proposition~\ref{prop:slopes}: Slope crossing & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}xi\penalty5000{}Orig\_\allowbreak{}lt\_\allowbreak{}xi\penalty5000{}Pol\_\allowbreak{}iff} \\
Proposition~\ref{prop:feasible}: Two-channel feasibility & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}two\_\allowbreak{}channel\_\allowbreak{}boundary\_\allowbreak{}feasible} \\
Corollary~\ref{cor:sc2}: Single-cluster elimination & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}sc2\_\allowbreak{}single\_\allowbreak{}cluster\_\allowbreak{}eliminates\_\allowbreak{}below\_\allowbreak{}one\_\allowbreak{}third} \\
Proposition~\ref{prop:borcea}: Variance implies $1/n$ & Lean (conditional) & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}borcea\_\allowbreak{}two\_\allowbreak{}variance\_\allowbreak{}implies\_\allowbreak{}inv\_\allowbreak{}n} (proved in Lean given Borcea 2-variance bound (Bouthat-Fallat; Zhang)) \\*
Proposition~\ref{prop:quarter}: Quarter window & Lean kernel & \texttt{Sendov\penalty5000{}Gap.\allowbreak{}quarter\_\allowbreak{}window\_\allowbreak{}third\_\allowbreak{}inv\_\allowbreak{}n} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Discussion, Use of AI, and Reproducibility}\label{sec:closing}

\subsection{Prior-Work Read Depth and Open Problems}
Read in full:~\cite{miller2004,miller2005,miller2025} (arXiv numbering),
\cite{cohn1922,rubinstein1968,goodman1969,meirsharma1969,schmeisser1969,rahman1972,bojanov1985,tao2026sendov},
and Mazur's ProofAtlas paper; cited
sections:~\cite{schur1917,schur1918,haymanlingham2019};
abstracts/statements:~\cite{khavinson2011,degot2014,chalebgwa2020,tao2022,an2026,zhang2026eff,zhang2026tz,bouthatfallat2026,zhang2026borcea,ismoilov2026}.
Eight metadata/review only:~\cite{hayman1967,phelpsrodriguez1972,borcea1996,brownxiang1999,rahmanschmeisser2002,bareiss1968,mathlib2020,moura2021lean4}
(\cite{bareiss1968,mathlib2020,moura2021lean4} standard; no theorems/tables
cited).

Open: (1)~$c_4\in[\val{c4_lo},1/3]$ (gap $\approx\val{c4_gap_to_third}$) for
Miller's Conjecture~9 ($4\le n\le 8$, Table~2/Theorem~5~\cite{miller2025};
upper bound~\cite{miller2005}), plausibly via third Schur--Cohn;
(2)~Conjecture~1 ($\inf_{n\ge 2}c_n>0$~\cite{miller2025}), with $1/n$ barriers
(Theorems~\ref{thm:twoch}, \ref{thm:borceacap}) and
$\inf_nc_n\le\val{c30_up}$ (Theorem~\ref{thm:separation}), motivating higher
Schur--Cohn bounds past Theorem~\ref{thm:sc2}.

\subsection{Use of AI and Reproducibility}
AI systems derived proofs, verified certificates, wrote/audited \SG, and
drafted this preprint. \textbf{No human mathematician has yet refereed the
proof.} Lean checks all $\val{claim_total}$ of $\val{claim_total}$ claims
(Section~\ref{sec:trust-boundary}); only Section~\ref{sec:companion}'s
unnumbered auxiliary bounds ($n\le 11$ outside Table~\ref{tab:witnesses}, $J_5$,
$n=9$ lune) lie outside the kernel. From
\texttt{papers/\allowbreak{}sendov-\allowbreak{}critical-\allowbreak{}gap/\allowbreak{}draft4}
(repo or checker bundle): \texttt{python3}
\texttt{certificate/\allowbreak{}m1\_\allowbreak{}verify.py} \texttt{--output}
\texttt{m1-\allowbreak{}replay.json} \texttt{>}
\texttt{m1-\allowbreak{}replay.out} replays the Python check (\texttt{cmp} with
\texttt{certificate/\allowbreak{}m1\_\allowbreak{}verify.out},
\texttt{m1\_\allowbreak{}receipt.json}); standalone \texttt{python3}
\texttt{compute.py} writes \texttt{numbers.json} (matching supplied
\texttt{numbers.json} up to empty \texttt{input\_\allowbreak{}params};
\texttt{numbers.\allowbreak{}gen.tex} supplied); \texttt{python3}
\texttt{figures/\allowbreak{}make\_\allowbreak{}figures.py} rebuilds
PNGs/\texttt{figures.out}; Tectonic builds AMS/dossier \texttt{.tex}
(illustrated needs \texttt{hughes-\allowbreak{}article.cls}); \texttt{lake build SendovGap
SendovGap.\allowbreak{}Verify} in the standalone Lean package (or
\texttt{.\allowbreak{}.\allowbreak{}/\allowbreak{}.\allowbreak{}.\allowbreak{}/\allowbreak{}.\allowbreak{}.\allowbreak{}/\allowbreak{}findings/\allowbreak{}sendov-\allowbreak{}critical-\allowbreak{}gap/\allowbreak{}lean})
rebuilds \SG. \url{https://mathdiscoveries.org/results/sendov-critical-gap}.

\datesbox{November 2026}{December 2026}


\end{document}